\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\usepackage{placeins}
\definecolor{nblue}{HTML}{245A84}
\definecolor{nred}{HTML}{A54B29}
\definecolor{ngreen}{HTML}{22715E}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Higher extension-closed subcategories and induced n-exact structures over Nakayama algebras},pdfauthor={Heehyun Lee}}
\newcommand{\E}{\mathcal E}
\providecommand{\rad}{\operatorname{rad}}
\newcommand{\M}{\mathcal M}
\newcommand{\U}{\mathcal U}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\add}{\operatorname{add}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\GF}{\mathcal G_F}
\newcommand{\W}{\mathcal W}
\newcommand{\EP}{\mathbb E_{\mathrm p}}
\newcommand{\st}{\underline{\operatorname{mod}}}
\newcommand{\shom}{\underline{\operatorname{Hom}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\usepackage[letterpaper,hmargin=1.0in,top=0.94in,bottom=0.94in]{geometry}
\title[Induced higher exact structures over Nakayama algebras]
{Higher extension-closed subcategories and induced
  $n$-exact structures over Nakayama algebras}
\author{Heehyun Lee}
\date{}
\begin{document}
\begin{abstract}
Let $\mathcal M$ be an $n$-cluster tilting subcategory of the module
category of a finite-dimensional Nakayama algebra over an algebraically
closed field, with $n\ge 2$. We give a finite
criterion for a subcategory of $\mathcal M$ to be closed under
$n$-extensions. The criterion uses the kernel $K$ of the last
epimorphism in a reduced indecomposable admissible sequence. Minimal
approximations of $K$ recover the sequence, including its differentials,
and give the middle terms forced by its endpoints. For each indecomposable $Z$ in the closed subcategory,
the simple functor at $Z$ occurs in the contravariant defect with
multiplicity $\dim_k\operatorname{Ext}^1_\Lambda(Z,K)\le1$. We compute the relative higher Auslander--Reiten
translate from Yoneda pushouts at a fixed endpoint. For the canonical
exact envelope of a closed subcategory, we characterize the first
degree in which the comparison with ambient extensions fails. On
radical-square-zero lines and cycles we compute this comparison in every
degree and describe its image on the graded Yoneda algebra of the
retained simple modules.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Let $\M$ be an $n$-cluster tilting subcategory of
$\operatorname{mod}\Lambda$, with $n\ge2$. A full additive subcategory
$\U\subseteq\M$ is closed under $n$-extensions if every class in
$\Ext^n_\Lambda(X,Y)$ with $X,Y\in\U$ has a representative whose
middle terms belong to $\U$. Even when the indecomposable modules are
known, this definition calls for representatives with arbitrary end
terms. Moreover, an admissible sequence with all its terms in $\U$ can
become almost split after restriction to $\U$.

For example, let $\Lambda=k(1\to\cdots\to6)/J^5$ and write $[a,b)$
for the interval with composition factors at $a,\ldots,b-1$, starting
at the top. Set $x_i=[1,i+1)$ and $y_i=[i+1,7)$ for $1\le i\le5$.
The projective and injective modules generate a $2$-cluster tilting
subcategory $\M$. Its $2$-almost split sequence ending at $x_2$ starts
at $y_3$. In $\U=\add(x_2\oplus y_2\oplus x_4\oplus y_4)$ the
$2$-almost split sequence ending at the same object is
\[
  0\longrightarrow y_4\longrightarrow y_2\longrightarrow x_4
   \longrightarrow x_2\longrightarrow0.
\]
Its contravariant defect has length two in $\M$ and is simple in $\U$.
Indeed, the map $x_3\to x_2$ fails to factor through $x_4\to x_2$,
and $x_3$ is absent from $\U$ (Proposition~\ref{defectrect} and
Example~\ref{rel:gamma-six}).

\subsection*{Main results}
We call a nonsplit admissible sequence \emph{elementary} if it is
indecomposable as a complex and all its differentials lie in the
radical. Its endpoints may themselves decompose. Theorem~\ref{mainthm}
classifies these sequences up to isomorphism of complexes, allowing
isomorphisms at both ends. If $K$ is the kernel of the last deflation,
a minimal left $\M$-approximation $K\rightarrowtail L$ gives that
deflation as its cokernel. Successive minimal right approximations of
$K$ and their kernels recover the sequence to the left. The possible
$K$ are precisely the indecomposables outside $\M$ satisfying
$\Ext^i(K,\M)=0$ for $1\le i\le n-2$. The argument works in any
essentially small, Hom-finite, idempotent-complete $k$-linear exact
category with an $n$-cluster tilting subcategory.

For a Nakayama algebra, these kernels form a finite set of intervals.
A subcategory $\U$ is closed under $n$-extensions precisely when, for
each interval on this list, membership of both endpoints in $\U$
implies membership of every middle term. This criterion includes
extensions with decomposable endpoints. Lemma~\ref{approxlem} computes the minimal
approximations from interval endpoints. Propositions~\ref{transport}
and~\ref{movemiddle} describe how the class and its middle terms
change under pullback and pushout.

Fix an indecomposable $X$ in an $n$-extension closed $\U$. Among the
indecomposable targets $Y$ with $\Ext^n_\Lambda(X,Y)\ne0$, put
$Y\preceq_X Z$ if some $Y\to Z$ induces a nonzero pushout. The
nonempty antichains in this order parametrize the reduced nonsplit
sequences ending at $X$. When $X$ is relatively nonprojective, the
greatest target is $\tau_{n,\U}X$ (Theorems~\ref{rel:normal}
and~\ref{rel:translation}). The last kernel also determines the
composition factors of the contravariant defect. For an elementary
sequence the multiplicity of the simple functor at $Z$ is
$\dim_k\Ext^1_\Lambda(Z,K)\le1$. Its support determines which
$n$-exact substructures contain the sequence
(Theorem~\ref{def:thin} and Corollary~\ref{def:substructures}).
The multiplicity bound extends to Brauer tree algebras.
Example~\ref{def:d4} exhibits its failure for a higher Auslander
algebra of type~$A$, even though the degree-$n$ extension spaces
between indecomposable objects of $\M$ have dimension at most one.

In global dimension $n$, the classification of the ambient
$n$-cluster tilting subcategories gives explicit formulas for closure
and relative translation (Section~\ref{even:section}). We also study
the inclusion of the canonical exact envelope $\E_{\U}$ into
$\operatorname{mod}\Lambda$. If its extension comparison fails, the
first such degree is
\[
 \min\{q>0:\Ext^q_\Lambda(P,I)\ne0
   \text{ for some }P\text{ projective and }I\text{ injective in }
       \E_{\U}\}.
\]
In that degree every comparison map is still injective. For a
representation-finite ambient algebra, the number of indecomposable
nonprojective modules is a sharp upper bound on a finite first failure
(Theorem~\ref{env:first} and Corollary~\ref{env:bound}). For
radical-square-zero lines and cycles we compute the envelope and all
comparison maps. On the retained simples, the image of the graded
Yoneda algebra is generated in degrees zero and $n$
(Theorem~\ref{fam:yoneda}).

\subsection*{Conventions and relation to earlier work}
For the interval calculations, $k$ is algebraically closed and
$\Lambda$ is a basic connected finite-dimensional Nakayama
$k$-algebra. All modules are finite-dimensional right modules. We
choose arrows $i\to i+1$, so radical layers have increasing indices.
If the projective cover $P_a$ has length $c_a$, set $p(a)=a+c_a$ and
write
\[
 [a,b)=P_a/\rad^{b-a}P_a,\qquad a<b\le p(a).
\]
On a cycle with $N$ vertices, simultaneous translation of the pair
$(a,b)$ by $N$ gives the same module. For maps between two intervals
we keep track of their relative lifts. On a line all indices lie in
the finite strip. We write $J$ for the arrow ideal and $D$ for
$k$-duality.

The subcategory $\M$ is functorially finite and satisfies
\begin{equation}\label{ct}
\begin{aligned}
\M&=\{X:\Ext^i_\Lambda(X,\M)=0\text{ for }1\le i<n\}\\
  &=\{Y:\Ext^i_\Lambda(\M,Y)=0\text{ for }1\le i<n\}.
\end{aligned}
\end{equation}
In particular, $\M$ contains the projectives and the injectives. All
subcategories considered for extension closure are full, additive, and
closed under isomorphisms and direct summands. For a product of
connected algebras, these conventions give componentwise Hom and Ext
tests. Morita equivalence transports the constructions to the basic
algebra.

Jasso's induced $n$-exact structure on $\M$ consists of the
module-exact sequences with $n+2$ terms in $\M$
\cite[Theorem~4.14]{Jasso}. Klapproth constructs the restricted
structure on an $n$-extension closed subcategory \cite{Klapproth}.
Kvamme proves existence of representatives and characterizes the
exact category in which such a subcategory is $n$-cluster tilting
\cite{Kvamme}. The quotient equivalence of Demonet and Liu identifies
the relevant perpendicular category modulo maps through $\M$ with a
functor category \cite{DemonetLiu}. Klapproth recovers the homotopy
class of an $n$-exact sequence from a projective resolution of its
defect \cite[Lemma~2.21]{KlapprothMax}. Here the last kernel in the
ambient exact category gives the differentials of a reduced
representative by successive approximations. August et al.\ use minimal
representatives with fixed ends and give an indecomposable-endpoint
test under an additional higher quotient closure hypothesis
\cite[Proposition~2.6 and Theorem~3.20]{AugustEtAl}.
Fedele identifies the left end of a relative higher almost split
sequence using covers \cite{fedele}. We compute that end from the
restricted action on $\Ext^n$. Our description of substructures uses
the classification by Serre subcategories of defects due to Hu, Ma,
Zhang and Zhou \cite{Defect}.

Vaso classifies the ambient subcategories in global dimension $n$
\cite{vasodirected}. Herschend, J{\o}rgensen and Vaso describe the
higher wide subcategories and alternating sequences for the homogeneous
linear algebras \cite{hjv}. Here those sequences determine all
$n$-extension closed subcategories in that family.
Herschend, Kvamme and Vaso treat $n\mathbb Z$-cluster tilting
subcategories \cite{HKV}. The interval tests below use only the two
perpendicular equalities in \eqref{ct} for a given marking.
Baur and Coelho Sim\~oes give a surface model for modules over string
algebras \cite{BaurSimoes}. Our strip and annulus record the lifts of
interval maps needed for approximation. Appendices~\ref{sec:generators}
and~\ref{sec:recover} apply the closure rules to minimal generators
and their replacements, and give examples of inequivalent induced
structures with the same one-round closure rule after freezing projectives.

\section{Marked intervals and approximation}\label{sec:intervals}

\subsection{The strip and its periodic quotient}
Number the vertices of the line, or of the universal cover of the cycle,
so that each arrow has the form $i\to i+1$. With our right-module
convention, the radical layers of $P_a$ are labelled
$a,a+1,\ldots,p(a)-1$. We identify the interval $[a,b)$,
where $a<b\le p(a)$, with the arc from $a$ on the lower boundary
of the strip to $b$ on the upper boundary. The arc is \emph{marked}
if its interval belongs to $\ind\M$. The longest interval starting
at $a$ is $P_a$, and the longest interval ending at $b$ is the
injective envelope of $S_{b-1}$.

On a cycle with $N$ vertices, the quotient of the strip by translation
through $N$ is an annulus. The intervals $[a,b)$ and $[a+N,b+N)$
represent the same module. To describe a map, fix a lift of its source
and vary the lift of its target. Translating both lifts together
preserves the map.

\subsection{Overlap maps and extremal approximations}

\begin{lemma}[Overlap maps]\label{homlem}
Fix a lift $I=[a,b)$. The lifts $[u,v)$ of $J$ satisfying
$u\le a<v\le b$ index a basis of $\Hom_\Lambda(I,J)$.
The corresponding \emph{standard map} sends the top generator of $I$
to the basis vector in radical layer $a-u$ of $J$.
For standard maps $I\to J\to H$, align the two lifts of $J$ and
write $[w,z)$ for the resulting lift of $H$. The composite is the
standard map for this lift if $a<z$, and is zero otherwise.
\end{lemma}

\begin{proof}
A map is determined by the image of the top generator at vertex $a$.
The basis vectors of $J$ at this vertex correspond to the lifts with
$u\le a<v$. Such a vector can be the image of the generator precisely
when it is annihilated by $(\rad\Lambda)^{b-a}$, that is, when $v\le b$.
For the remaining vectors, the path of length $b-a$ has nonzero images
in distinct radical layers, so no cancellation is possible. This gives
the asserted basis. Under composition, the vector at label $a$ survives
in $[w,z)$ precisely when $a<z$.
\end{proof}

\begin{lemma}[Extremal endpoints]\label{approxlem}
For a fixed lift $K=[a,b)$, set
\[
\begin{aligned}
\mathcal R(K)
 &=\min_{\le}\{(u,v):[u,v)\text{ marked},\ a\le u<b\le v\},\\
\mathcal L(K)
 &=\max_{\le}\{(w,z):[w,z)\text{ marked},\ w\le a<z\le b\},
\end{aligned}
\]
using the componentwise order on relative lifts. List the two sets as
$\{(u_j,v_j)\}_{j=1}^s$ and $\{(w_j,z_j)\}_{j=1}^t$ in increasing
order of first coordinate. In each list the second coordinates strictly
decrease. The standard maps give a minimal right $\M$-approximation
and a minimal left $\M$-approximation, respectively,
\[
 \rho_K:R_K=\bigoplus_{j=1}^s[u_j,v_j)\longrightarrow K,
 \qquad
 \lambda_K:K\longrightarrow L_K=\bigoplus_{j=1}^t[w_j,z_j).
\]
Their kernel and cokernel are
\begin{align}
 \ker\rho_K
   &\cong\bigoplus_{j=1}^{s-1}[u_{j+1},v_j)\oplus[b,v_s),
   \label{ker}\\
 \operatorname{coker}\lambda_K
   &\cong\bigoplus_{j=1}^{t-1}[w_j,z_{j+1})\oplus[w_t,a).
   \label{coker}
\end{align}
Empty intervals are omitted.
\end{lemma}

\begin{proof}
By Lemma~\ref{homlem}, the standard map $[u,v)\to K$ factors by
standard maps through an aligned marked lift $[x,y)$ precisely when
\[
 a\le x\le u<b\le y\le v.
\]
There are finitely many candidates since $a\le u<b$ and $v\le p(u)$.
Each candidate lies above a minimal one, so every basis map into $K$
from a marked interval factors through $\rho_K$. This gives the right
approximation. Distinct minimal pairs are incomparable, which gives
the asserted order of their second coordinates.

To see minimality, suppose $\rho_K h=\rho_K$. For each summand of
$R_K$, compare the coefficient of its chosen standard map to $K$.
A contribution through another summand would give an aligned candidate
below the chosen minimal pair. Thus only the identity lift of that
summand contributes, and its coefficient in $h$ is one. The summands
are pairwise nonisomorphic, since two lifts of the same interval differ
by a period shift and hence are comparable. It follows that $h$ is the
identity modulo the Jacobson radical of $\operatorname{End}(R_K)$,
so $h$ is invertible. The dual argument gives the minimal left
approximation. Since $\M$ contains the projective cover and injective
envelope of $K$, $\rho_K$ is epic and $\lambda_K$ is monic. In
particular, $u_1=a$ and $z_1=b$.

We compute the kernel on the strip. Write $e_j(d)$ for the basis
vector of $[u_j,v_j)$ at $d$, with $e_j(d)=0$ outside this interval.
For $j<s$, the two basis vectors at $u_{j+1}$ have the same image
in $K$. Their difference
\[
 e_j(u_{j+1})-e_{j+1}(u_{j+1})
\]
therefore lies in the kernel. Following it along the arrows gives
$e_j(d)-e_{j+1}(d)$ up to $v_{j+1}-1$, and then $e_j(d)$ up to
$v_j-1$. It generates $[u_{j+1},v_j)$. If $b<v_s$, the vector
$e_s(b)$ generates a further interval $[b,v_s)$.

To see that these intervals form a direct sum equal to the kernel,
fix a layer $d$ and abbreviate $e_j(d)$ to $e_j$. For $a\le d<b$,
the active summands are the first $r$ for some $r$, and $\rho_K(d)$
is the sum map $k^r\to k$. The displayed generators at $d$ are
$e_1-e_2,\ldots,e_{r-1}-e_r$, a basis of its kernel. For $d\ge b$,
the target is zero. If $r>0$ summands remain, the generators at $d$
are
\[
 e_1-e_2,\ \ldots,\ e_{r-1}-e_r,\ e_r.
\]
Here $e_r$ is the surviving component of the $r$th difference if
$r<s$, and comes from $[b,v_s)$ if $r=s$. These vectors form a basis
of $k^r$, proving \eqref{ker}.

Dualizing and reversing the layer labels by $d\mapsto-d-1$ sends
$[w_j,z_j)$ to $[-z_j,-w_j)$. Applying \eqref{ker} to the dual of
$\lambda_K$ and reflecting back gives \eqref{coker}. On a cycle the
same decompositions push down from the strip, with a separate basis
vector for each occurrence of a vertex.
\end{proof}

\subsection{Higher kernels and cokernels}

\begin{remark}[Marked arcs and the induced structure]\label{arccat}\label{surfthm}
The additive, idempotent-complete $k$-linear category $\A_\M$
generated by the marked arcs, with maps and composition as in
Lemma~\ref{homlem}, is equivalent to $\M$. Indeed, the lemma identifies
the morphism spaces, and every indecomposable in $\M$ is marked.
Under this equivalence, the induced $n$-exact structure on $\M$
consists of the complexes of $n+2$ marked sums whose corresponding
module sequences, with zero at each end, are exact
\cite[Theorem~4.14]{Jasso}. Exactness can be checked at each vertex.
\end{remark}

\begin{proposition}[Cutting a map and completing its higher kernel]\label{cutprop}
For a standard map $f:[a,b)\to[u,v)$ with $u\le a<v\le b$,
\[
 \ker f\cong[v,b),\qquad \operatorname{im}f\cong[a,v),\qquad
 \operatorname{coker}f\cong[u,a).
\]
Thus $f$ is monic precisely when $v=b$, and epic
precisely when $u=a$.

For any map $f:I\to J$ in $\M$, put $K_0=\ker f$ and take successive
minimal right approximations $R_j\twoheadrightarrow K_j$ with kernel
$K_{j+1}$ for $0\le j\le n-2$. Then
\[
 K_{n-1}\longrightarrow R_{n-2}\longrightarrow\cdots
 \longrightarrow R_0\longrightarrow I
\]
is an $n$-kernel of $f$. Dually, successive minimal left approximations
starting from $\operatorname{coker}f$ give an $n$-cokernel.
\end{proposition}

\begin{proof}
The standard map identifies the layers $a,\ldots,v-1$ and kills the
remaining source layers. This gives the three interval formulas.

For a general $f$, compute $K_0$ vertexwise with its induced arrow
maps. To recover its interval summands, let $r(i,j)$, for $i\le j$, be the rank of
the path $i\to j$ in $K_0$ on the line or its pullback to the cover
of the cycle. Take $r(i,i)=\dim K_0(i)$ on the chosen lift and
extend by zero outside the finite line. Since $r(i,j)$ counts the
lifted intervals containing both $i$ and $j$, the multiplicity of
$[a,b)$ is
\[
 r(a,b-1)-r(a-1,b-1)-r(a,b)+r(a-1,b).
\]
Lemma~\ref{approxlem} now computes the successive approximations and
their kernels summandwise.

By dimension shifting, $K_{n-1}\in\M$ (Lemma~\ref{orthlem}).
Splice the short exact sequences
$0\to K_{j+1}\to R_j\to K_j\to0$ with $K_0\hookrightarrow I$.
For $T\in\M$, each $\Hom(T,R_j)\to\Hom(T,K_j)$ is surjective by
right approximation. Also, every map $T\to I$ killed by $f$ factors
uniquely through $K_0$. Hence the sequence obtained by applying
$\Hom(T,-)$ is exact from $0\to\Hom(T,K_{n-1})$ through
$\Hom(T,I)$, with outgoing map $\Hom(T,f)$. This is the defining
property of an $n$-kernel. The $n$-cokernel statement is dual.
\end{proof}

\paragraph{A first approximation in the finite strip.}
For $\Gamma_6=kA_6/J^5$, mark the projectives and injectives as in
Proposition~\ref{linear}. The minimal approximations of $K=[3,5)$ are
$[3,7)\twoheadrightarrow K$ on the right and $K\hookrightarrow[1,5)$
on the left. Their kernel and cokernel are $[5,7)$ and $[1,3)$.
Splicing at $K$ gives
\[
 0\longrightarrow[5,7)\longrightarrow[3,7)\longrightarrow[1,5)
 \longrightarrow[1,3)\longrightarrow0.
\]
Figure~\ref{fig:lin} shows the two cuts.
Section~\ref{sec:extclasses} returns to this sequence.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.76cm,y=1cm,font=\footnotesize,line cap=round]
\foreach \offset/\heading in
  {0/{Approximating $K$},7/{Kernel and cokernel}}{
  \begin{scope}[shift={(\offset,0)}]
  \draw[gray] (1,0)--(7,0) (1,1.65)--(7,1.65);
  \foreach \j in {1,...,7}{
    \fill (\j,0) circle (1.2pt) node[below] {$\j$};
    \fill (\j,1.65) circle (1.2pt) node[above] {$\j$};
  }
  \node at (4,2.43) {\heading};
  \end{scope}
}
\draw[black,dashed,thick] (3,0)--(5,1.65);
\draw[nblue,thick] (3,0)--(7,1.65);
\draw[nred,thick] (1,0)--(5,1.65);
\begin{scope}[shift={(7,0)}]
\draw[nblue,thick] (5,0)--(7,1.65);
\draw[nred,thick] (1,0)--(3,1.65);
\end{scope}
\end{tikzpicture}
\caption{The minimal right and left approximations of the dashed interval
$K=[3,5)$ are shown on the left in blue and red. Their kernel $[5,7)$
and cokernel $[1,3)$ are shown on the right in the same colours.}
\label{fig:lin}
\end{figure}

\section{Indecomposable higher extensions and extension closure}\label{sec:closure}
\subsection{The ambient exact category}
Throughout this subsection and the next, $\mathcal E$ is an essentially
small, idempotent-complete, Hom-finite $k$-linear exact category over a
field $k$. Write $\Ext^i=\Ext^i_{\mathcal E}$ for Yoneda extensions.
The Krull--Schmidt property follows from the finiteness of endomorphism
algebras and splitting of idempotents. We assume $n\ge2$ and that
$\M\subseteq\mathcal E$ is $n$-cluster tilting in the exact-category
sense. Thus every object has a left $\M$-approximation which is an
inflation and a right $\M$-approximation which is a deflation, and
\[
 \M={}^{\perp_{1,\dots,n-1}}\M=\M^{\perp_{1,\dots,n-1}},
\]
where the left perpendicular tests $\Ext^i(E,M)$ and the right
perpendicular tests $\Ext^i(M,E)$, for all $M\in\M$ and $1\le i<n$,
using Yoneda extensions in $\mathcal E$. We use the
induced $n$-exact structure, whose admissible complexes are the
$\mathcal E$-acyclic complexes on $n+2$ terms in $\M$
\cite[Theorem~4.14]{Jasso}. Acyclicity means splicing conflations in
$\mathcal E$, so the kernel of the final deflation is an actual
object of $\mathcal E$. Write $\ind\mathcal E$ for the set of
indecomposable isomorphism classes. All subcategories used for closure
are full, additive, replete and closed under direct summands.

\begin{definition}[Extensions with fixed end terms]
For $X,Y\in\M$, a representative of $\xi\in\Ext^n(X,Y)$ in $\M$ is
an $\mathcal E$-acyclic complex
\begin{equation}\label{yon}
 0\longrightarrow Y\longrightarrow E_n\longrightarrow\cdots
 \longrightarrow E_1\longrightarrow X\longrightarrow0
\end{equation}
with $E_i\in\M$ representing $\xi$ under Yoneda equivalence in
$\mathcal E$. This equivalence fixes both ends. Such a representative
exists for every $\xi$ \cite[Proposition~3.17]{Kvamme}.
We call a representative nonsplit if its class is nonzero.
\end{definition}

\begin{definition}[Closure under $n$-extensions]\label{def:closed}
A subcategory $\U\subseteq\M$ is $n$-extension closed in $\M$ if
for all $X,Y\in\U$ every $\xi\in\Ext^n(X,Y)$ admits a
representative \eqref{yon} with all $E_i$ in $\U$.
The end terms may have arbitrary finite multiplicities.
\end{definition}

\begin{definition}[Minimal and reduced representatives]
A representative is \emph{minimal} with fixed end terms when the
differentials between its middle terms belong to the categorical
radical. A complex is \emph{reduced} when all differentials belong
to the radical, including the two end maps. In a Krull--Schmidt
category a differential lies in the radical precisely when its
components between indecomposable summands are nonisomorphisms.
\end{definition}

\begin{lemma}[Testing closure on minimal representatives]\label{minimalrep}
Fix $X,Y\in\M$ and $\xi\in\Ext^n(X,Y)$. Every representative of
$\xi$ in $\M$ is isomorphic, as a complex, to the direct sum of a
minimal representative and two-term identity complexes in the middle
degrees. The minimal representative is unique up to isomorphism of
complexes. In particular, $\U$ satisfies Definition~\ref{def:closed}
if and only if the middle terms of one minimal representative of
each class with ends in $\U$ belong to $\U$. Arbitrary intersections
of $n$-extension closed subcategories are $n$-extension closed.
\end{lemma}
\begin{proof}
An invertible component of an internal differential splits off a
two-term identity complex. The projection onto the remaining complex
is the identity on $X$ and $Y$, so it preserves the Yoneda class.
Each cancellation removes two indecomposable summands. This proves
existence. We give the uniqueness argument for the exact ambient
category (cf.\ \cite[Proposition~2.6]{AugustEtAl} in the abelian case).

Write $h_A=\Hom_{\M}(-,A)$ and $e:E_1\to X$. For $T\in\M$, let
$D_\xi(T)$ be the image of $\Hom(T,X)\to\Ext^n(T,Y)$,
$f\mapsto f^*\xi$. To identify its kernel, put $C_0=\ker e$ and
write the remaining conflations in \eqref{yon} as
$C_j\rightarrowtail E_{j+1}\twoheadrightarrow C_{j-1}$
for $1\le j<n$, where $C_{n-1}=Y$. The connecting map
$\Hom(T,X)\to\Ext^1(T,C_0)$ has kernel $\operatorname{im}\Hom(T,e)$.
Each subsequent connecting map
$\Ext^j(T,C_{j-1})\to\Ext^{j+1}(T,C_j)$ is injective because
$\Ext^j(T,E_{j+1})=0$. Their composite with the first map sends
$f$ to $f^*\xi$. Applying $h$ to \eqref{yon} therefore gives a
projective resolution
\[
0\longrightarrow h_Y\longrightarrow h_{E_n}\longrightarrow\cdots
 \longrightarrow h_{E_1}\longrightarrow h_X\longrightarrow D_\xi
 \longrightarrow 0
\]
in the category of additive functors $\M^{\mathrm{op}}\to\mathrm{Ab}$.
Exactness through $h_{E_1}$ follows from the $n$-kernel property, and
the representable functors are projective by Yoneda. Two representatives of the same class
give resolutions of the same functor. Projective comparison and
Yoneda full faithfulness make their underlying complexes homotopy
equivalent. Split off all adjacent identities on both sides. The
remaining radical complexes are still homotopy equivalent. In each
degree an endomorphism homotopic to the identity differs from it by
a sum of composites with radical differentials. That difference lies
in the Jacobson radical. The two composites of a homotopy equivalence
with a homotopy inverse are therefore termwise invertible, so the
reduced complexes are isomorphic.

Starting from an internally minimal complex, only identities at its
two ends have to be restored from the reduced part. Their objects
are determined up to isomorphism by that part and the prescribed
$X,Y$, by Krull--Schmidt cancellation. Thus the internally minimal
complex is unique up to isomorphism. If a class has a representative
in $\U$, summand closure puts its minimal representative in $\U$ as
well. Conversely, a minimal representative in $\U$ is itself the
representative required by Definition~\ref{def:closed}. This gives
the criterion and, by applying it to a fixed class in each member
of an intersection, the intersection assertion.
\end{proof}

\begin{remark}[The zero class with fixed ends]
For $n=2$ and nonzero $X,Y$, the complex
\[
0\longrightarrow Y\xrightarrow{1_Y}Y\xrightarrow{0}X
  \xrightarrow{1_X}X\longrightarrow0
\]
represents the zero class with fixed ends and is minimal: its only
middle-to-middle differential is zero. It is not reduced, since both end
maps are identities. Canceling the endpoint identity complexes leaves the
zero complex. The classification below uses isomorphisms of complexes,
including the end terms, whereas $\Ext^2(X,Y)$ uses Yoneda equivalence
fixing those ends.
\end{remark}

\begin{definition}[Approximations]
A right $\M$-approximation $r:R\to K$ has $R\in\M$ and every map
from an object of $\M$ to $K$ factors through $r$. It is right
minimal if $rh=r$ forces $h$ to be invertible. Left approximations
and their minimality are dual.
\end{definition}
An admissible approximation can be chosen minimal. Indeed, if $rh=r$
with $h$ noninvertible, the Fitting decomposition of $h$ splits
off a nonzero summand on which $r$ vanishes. Repeating this finite
procedure leaves a minimal approximation. A direct summand of a
conflation is a conflation in an idempotent-complete exact category,
so deleting a zero source summand preserves deflations; the same
argument applies to inflations. Minimal approximations are unique
up to isomorphism over their target, or under their source, by mutual
factorization.

\subsection{The kernel of the final deflation}
\begin{theorem}[Kernel classification and higher extension closure]\label{mainthm}
Let $\mathcal E$ be an essentially small, Hom-finite, idempotent-complete
$k$-linear exact category and $\M\subseteq\mathcal E$ an $n$-cluster
tilting subcategory, $n\ge2$. Put
\[
 \K_n=\{K\in\ind\mathcal E\setminus\ind\M:
  \Ext^i_{\mathcal E}(K,\M)=0\quad(1\le i\le n-2)\}.
\]
For $K\in\K_n$ choose a minimal left approximation
$K\rightarrowtail L_K$ with cokernel $X_K$. Set $K_0=K$ and take
minimal right approximations $R_j\twoheadrightarrow K_j$ with kernel
$K_{j+1}$ for $0\le j\le n-2$. Set $Y_K=K_{n-1}$. Then $X_K,Y_K\in\M$
and splicing the conflations gives
\begin{equation}\label{delta}
 \delta_K:\quad 0\to Y_K\to R_{n-2}\to\cdots\to R_0\to L_K\to X_K\to0 .
\end{equation}
The assignment $K\mapsto\delta_K$ is a bijection onto the isomorphism
classes of reduced indecomposable nonsplit admissible $n$-exact
sequences. Isomorphisms here may change both ends. Its inverse takes
the kernel of the final deflation. Every admissible sequence is a
finite direct sum of these sequences and adjacent identity complexes,
uniquely up to isomorphism and reordering of indecomposable summands.

A full additive summand-closed subcategory $\U\subseteq\M$ is
$n$-extension closed if and only if, for every $K\in\K_n$,
\begin{equation}\label{criterion}
 X_K,Y_K\in\U \quad\Longrightarrow\quad L_K,R_0,\ldots,R_{n-2}\in\U .
\end{equation}
Both $X_K$ and $Y_K$ may be direct sums. Membership in $\U$ in
\eqref{criterion} means that all indecomposable summands of the
indicated object belong to $\U$.
\end{theorem}

\begin{lemma}[The ends of the two approximations]\label{orthlem}
For a conflation $K\rightarrowtail L\twoheadrightarrow X$ in which
the first map is a left $\M$-approximation, $X$ belongs to $\M$ if
and only if $\Ext^i(K,\M)=0$ for $1\le i\le n-2$.
Starting with any $K_0\in\mathcal E$, the right approximations of
Theorem~\ref{mainthm} satisfy $K_{n-1}\in\M$.
\end{lemma}
\begin{proof}
For $M\in\M$ the long exact sequence of Yoneda Ext gives
$\Ext^1(X,M)=0$ by the left approximation, and
$\Ext^{i+1}(X,M)\cong\Ext^i(K,M)$ for $1\le i\le n-2$ by rigidity.
Use the left perpendicular equality. Dually each right approximation
gives $\Ext^1(M,K_{j+1})=0$ and
$\Ext^i(M,K_{j+1})\cong\Ext^{i-1}(M,K_j)$ for $2\le i<n$.
Induction gives $\Ext^i(M,K_j)=0$ for $1\le i\le j\le n-1$.
Taking $j=n-1$ and using the right perpendicular equality gives
$K_{n-1}\in\M$.
\end{proof}

\begin{lemma}[Reconstruction]\label{reconlem}
In \eqref{yon} put $K=\ker(E_1\twoheadrightarrow X)$. The inflation
$K\to E_1$ is a left $\M$-approximation. The deflation $E_2\to K$
and the successive deflations onto its earlier kernels are right
$\M$-approximations.
\end{lemma}
\begin{proof}
For $M\in\M$, applying $\Hom(-,M)$ to the final conflation gives
\[
 \Hom(E_1,M)\longrightarrow\Hom(K,M)\longrightarrow\Ext^1(X,M)=0 .
\]
Thus the inclusion of $K$ is a left approximation. For the first
right approximation, let $H=\ker(E_2\to K)$. Shifting through
the conflations to the left of $H$ gives
$\Ext^1(M,H)\cong\Ext^{n-1}(M,Y)=0$, with $H=Y$ when $n=2$.
It follows from the conflation $H\rightarrowtail E_2\twoheadrightarrow K$
that every map $M\to K$ lifts to $E_2$. For a deflation farther to the
left, there are fewer shifts and the last Ext degree is still between
$1$ and $n-1$. This proves the remaining approximation assertions.
\end{proof}

We call a reduced indecomposable nonsplit admissible sequence
\emph{elementary}.
\begin{proof}[Proof of Theorem~\ref{mainthm}]
Lemma~\ref{orthlem} puts the two ends of \eqref{delta} in $\M$.
The conflation $K\rightarrowtail L_K\twoheadrightarrow X_K$ is
nonsplit, since a splitting would put $K$ in $\M$. Writing $\eta_j$ for the conflation
$K_{j+1}\rightarrowtail R_j\twoheadrightarrow K_j$, the successive
connecting maps
\[
 \Ext^{j+1}(X_K,K_j)\longrightarrow\Ext^{j+2}(X_K,K_{j+1})
 \qquad(0\le j\le n-2)
\]
splice with $\eta_j$. Their composite takes the class of the final
conflation to $[\delta_K]$. The $j$th map is injective because
$\Ext^{j+1}(X_K,R_j)=0$ for $0\le j\le n-2$.
In particular $[\delta_K]\ne0$.

Consider an arbitrary admissible sequence. By
Lemma~\ref{reconlem} its last kernel determines a left approximation
and a succession of right approximations. A redundant summand in
the target of the left approximation splits off an identity involving
the right end. A redundant source summand in a right approximation
maps to zero. Its inclusion into the kernel lifts through the next
right approximation, since that summand lies in $\M$. The lift is a
section and splits off an adjacent identity. At the far left the
kernel itself contains the summand, giving an identity involving $Y$.
After these cancellations the remaining maps to and from the successive
kernels are minimal.

Minimal approximations commute with finite direct sums. For example,
the diagonal sum of two right approximations is a right approximation.
For minimality, an endomorphism of the sum preserving this map has
invertible diagonal blocks, since each diagonal block preserves the
corresponding approximation. An off-diagonal block is killed by the
corresponding approximation, so all its components are radical:
an invertible component would exhibit a nonzero direct summand in
its kernel on which the approximation vanishes, contrary to minimality.
Modulo the radical the endomorphism is therefore invertible.
The left-hand argument is dual.
Consequently decomposing the last kernel decomposes its completion.
Each indecomposable summand satisfies the orthogonality condition by
Lemma~\ref{orthlem} applied to the final conflation. A kernel summand
in $\M$ yields a central identity complex.

For an indecomposable $K$ outside $\M$, a unit component in
$R_0\to K\to L_K$ would exhibit a nonzero summand of $R_0$ as a
direct summand of $K$. At a differential landing in $R_j$, a unit component would
split off a nonzero summand of $R_j$ inside $K_{j+1}=\ker(R_j\to K_j)$,
contradicting right minimality. A unit component of $L_K\to X_K$
would split off an identity at $X_K$ and leave a nonzero summand of
$L_K$ with zero component in $K\to L_K$, contradicting left minimality. Hence
$\delta_K$ is reduced. A nonzero reduced admissible complex has
nonzero last kernel: after minimization the completion of the zero
kernel is the zero complex. Since acyclicity is closed under direct
summands here, a nontrivial decomposition of $\delta_K$ would split
$K$. This proves indecomposability, even when an end term has several
summands. Taking the last kernel proves injectivity of the parametrization.
The preceding cancellation gives surjectivity. The category of
complexes on these finitely many degrees is Hom-finite with split
idempotents, so Krull--Schmidt gives uniqueness of the decomposition.

If $\U$ is $n$-extension closed, Lemma~\ref{minimalrep} applied to the
internally minimal $\delta_K$ gives \eqref{criterion}. Conversely take
a fixed-end minimal representative with ends in $\U$. Each reduced indecomposable summand has its two ends in $\U$
because its ends are direct summands of $Y$ and $X$. Condition
\eqref{criterion} puts each of its middle terms in $\U$. The remaining identities involve ends and
contribute only summands of those ends. This proves sufficiency.
\end{proof}

\paragraph{Scope of the classification.}
When $n=2$ the orthogonality condition on $K$ is empty. In particular,
for any finite-dimensional algebra $A$ over a field and any
$2$-cluster tilting $\M\subseteq\operatorname{mod}A$, each indecomposable
module outside $\M$ gives precisely one reduced indecomposable sequence.
For arbitrary $n$, the condition defining $\K_n$ selects the allowed
kernels. The argument also describes how to compute the closure of
a set $B\subseteq\ind\M$ in infinite representation type. Starting
from $B$, at each stage adjoin all middle summands of rules
\eqref{criterion} whose end summands are present. The union of the
finite stages is closed, since the finitely many end summands of
any one rule occur together at some finite stage. It is the least
closed set containing $B$ by induction on the stages.
If $\ind\M$ is finite, there are at most
$|\ind\M\setminus B|$ strict additions from a starting set $B$.
For Nakayama algebras $\K_n$ itself is finite and
Lemma~\ref{approxlem} gives its rules explicitly.
Kvamme's ambient realization theorem
\cite[Theorem~A]{Kvamme} can be used for an abstract $n$-exact
category when its exact realization satisfies the hypotheses above.

\paragraph{Defects over a special biserial algebra.}
Suppose that $k$ is algebraically closed, $\Lambda$ is a finite-dimensional
special biserial algebra and $\M=\add T$ for a basic $n$-cluster tilting
module. Write $A=\operatorname{End}_\Lambda(T)$ and
$\Gamma=\underline{\operatorname{End}}_\Lambda(T)$, the quotient of $A$
by maps factoring through projective $\Lambda$-modules.
Demonet and Liu's equivalence \cite[Theorem~3.2 and Proposition~3.9]{DemonetLiu}
identifies the indecomposables in $\K_n$ with the indecomposable right
$\Gamma$-modules via $K\mapsto D_K=\Ext^1_\Lambda(T,K)$. Indeed, their
equivalence takes the left perpendicular in degrees $1,\ldots,n-2$
modulo maps through $\M$ to the functor category on the projectively
stable $\M$. Evaluation at $T$ gives $\operatorname{mod}\Gamma$.
By rigidity, $\Ext^1_\Lambda(T,T)=0$, so Schr\"oer and Zimmermann's
theorem makes $\Gamma$ gentle whenever it is nonzero
\cite[Theorem~1.1]{SchroerZimmermann}. Its indecomposable string and
band modules therefore parametrize the elementary sequences up to
isomorphism of complexes. If $\Gamma=0$, there are no elementary sequences.
To recover the terms, view $D_K$ as an
$A$-module via $A\twoheadrightarrow\Gamma$. Applying $\Hom_\Lambda(T,-)$
to $\delta_K$ and augmenting by $D_K$ gives its minimal projective
resolution over $A$, by $n$-exactness, rigidity and reducedness.
The inverse of $\Hom_\Lambda(T,-)\colon\add T\simeq\operatorname{proj}A$
on the projective terms recovers the complex. The simple defects correspond
to the $n$-almost split sequences \cite[Section~3]{Iyama}.

\subsection{A decomposable end term}
\begin{example}[Nonconstant Kupisch series]
Take cyclic Kupisch series $(3,4,5,5,4)$ on $\mathbb Z/5$, set $U(a,\ell)=[a,a+\ell)$, and take
\[
\M=\add\bigl(\Lambda\oplus U(1,3)\oplus U(2,4)\oplus S_0\oplus S_2\oplus U(2,2)\bigr).
\]
Computing both first Ext-perpendiculars from projective covers gives, for tops $0,1,2,3,4$ respectively, the lengths $(1,3)$, $(3,4)$, $(1,2,4,5)$, $(5)$ and $(4)$. Hence $\M$ is $2$-cluster tilting. For $K=[3,5)=U(3,2)$, the right approximation is $P_3=[3,8)\to K$ and the left approximation is $K\to[1,5)\oplus[2,4)=P_1\oplus U(2,2)$. Thus the elementary sequence is
\[
0\to P_0\to P_3\to P_1\oplus U(2,2)\to U(1,3)\oplus S_2\to0.
\]
From $\{U(1,3),S_0\}$ successive rounds add
\[
\{U(2,4),P_1,U(2,2)\},\quad
\{P_2,S_2,P_0\},\quad
\{P_3,P_4\}.
\]
\end{example}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round]
\begin{scope}[x=.69cm,y=1cm]
  \foreach \y in {0,1.45}{\draw[gray!70] (.8,\y)--(8.2,\y);}
  \foreach \a in {1,...,8}{
    \fill (\a,0) circle(1.1pt) node[below] {\scriptsize $\a$};
    \fill (\a,1.45) circle(1.1pt) node[above] {\scriptsize $\a$};}
  \draw[nred,thick] (1,0)--(5,1.45);
  \draw[ngreen,thick] (2,0)--(4,1.45);
  \draw[black,dashed,thick] (3,0)--(5,1.45);
  \draw[nblue,thick] (3,0)--(8,1.45);
  \node[align=center] at (4.5,-.78) {Integer lift\\[-1pt]
    \scriptsize $K=[3,5)$,\quad $P_3=[3,8)$};
\end{scope}
\begin{scope}[shift={(8.65,.72)},scale=.82]
  \draw[gray!75] (0,0) circle(1.02) (0,0) circle(1.8);
  \foreach \a in {0,...,4}{\pgfmathsetmacro{\ang}{90-72*\a}
    \fill (\ang:1.02) circle(1.2pt) (\ang:1.8) circle(1.2pt);
    \node at (\ang:2.05) {\scriptsize $\a$};}
  \draw[black,dashed,thick] plot[domain=0:1,samples=70,variable=\t]
    ({90-72*(3+2*\t)}:{1.02+.78*\t});
  \draw[nblue,thick] plot[domain=0:1,samples=90,variable=\t]
    ({90-72*(3+5*\t)}:{1.02+.78*\t});
  \node at (0,-2.65) {Quotient by period $5$};
\end{scope}
\end{tikzpicture}
\caption{The dashed auxiliary interval $K$ has left approximation
$K\to[1,5)\oplus[2,4)$ (red and green) and right approximation
$[3,8)\to K$ (blue). Its cokernel is $[1,4)\oplus[2,3)$;
the kernel on the right is $[5,8)=P_0$. The blue arc makes one
full turn on the annulus.}\label{fig:five}
\end{figure}
August et al.\ prove that closure under extensions with indecomposable
ends suffices in the presence of closure under all $n$-quotients
\cite[Theorem~3.20]{AugustEtAl}. Here no $n$-quotient hypothesis is
imposed. The rule indexed by $U(3,2)$ has the three end summands
$P_0$, $U(1,3)$ and $S_2$. Its complex is indecomposable by
Theorem~\ref{mainthm}. Its fixed-end class has two components in
$\Ext^2(U(1,3),P_0)\oplus\Ext^2(S_2,P_0)$. The first syzygies
of the two source modules are $[4,5)$ and $[3,7)$, respectively.
For each, the unique lift of $P_0$ in \eqref{liftwindow} is $[5,8)$.
The representing overlaps have sources $[5,8)$ and $[7,8)$,
respectively. Both components are nonzero. If one vanished, adjoining
an identity at that summand to a minimal representative of the other
component would give a minimal representative with an endpoint
identity. This contradicts reducedness and Lemma~\ref{minimalrep}.

\paragraph{Verifying the three rounds.}
Applying \eqref{ker} and \eqref{coker} to the eleven unmarked
intervals gives the following rounds. Each kernel appears in the
first round in which all its end summands are present.

\[
\begin{array}{c|l|l}
\text{round}&\text{newly usable kernels } (a,\ell)&\text{new middle summands}\\ \hline
1&(2,3)&U(2,4),P_1,U(2,2)\\
2&(1,1),(1,2)&P_2,S_2,P_0\\
3&(0,2),(3,2),(3,3),(3,4),&P_3,P_4\\
 &(4,1),(4,2),(4,3)&\\
4&(3,1)&\varnothing
\end{array}
\]
The single kernel usable in the first round needs both initial objects. Neither alone starts the process. The initial pair is therefore a minimal generator. In Figure~\ref{fig:five}, the two left-approximation arcs give the decomposable right endpoint by \eqref{coker}; the full turn of the blue arc accounts for the tail $[5,8)$ in \eqref{ker}.

\begin{remark}[Final closure versus one-round data]
In this example the unique elementary rule with a decomposable right end
is indispensable for the \emph{classification} of reduced indecomposable
sequences, but it can be omitted without changing \emph{final} closure.
Indeed, whenever its ends $P_0,U(1,3),S_2$ are available, the following
three other elementary rules can be used:
\[
\begin{array}{c|c|l}
K&\text{end support}&\text{middle support}\\ \hline
U(3,3)&P_0,S_2&P_3,S_0,U(2,4)\\
S_4&P_0,U(1,3)&P_4,P_1\\
U(2,3)&S_0,U(1,3)&U(2,4),P_1,U(2,2)
\end{array}
\]
The first two rules can be applied in the same round and the third in
the next round. They eventually produce every middle summand of the
omitted rule. Thus every closed set for the ten remaining rules is also
closed under the eleventh. The difference is visible after one round. Starting
with $\{P_0,U(1,3),S_2\}$, the full table adds $U(2,2)$ immediately,
whereas the ten remaining rules first produce it in the second round.
\end{remark}

\section{Extension classes and change of endpoints}\label{sec:extclasses}
\subsection{Lifts and endpoint maps}
The projective cover $P_a\twoheadrightarrow[a,b)$ gives
$\Omega[a,b)=[b,p(a))$, where an empty interval denotes zero.
The endpoint function $p$ is nondecreasing on the covering line.
Indeed, $\rad P_a$ is a quotient of $P_{a+1}$ whenever it is nonzero.
We use these syzygy coordinates for right modules throughout
(cf.\ \cite[Section~2]{HKV}).

\begin{proposition}[Lifts giving extension classes]\label{liftthm}
Let $X$ and $Y$ be indecomposable intervals and let $q\ge1$.
Fix a lift $[s,t)$ of $\Omega^{q-1}X$ when this syzygy is nonzero.
The lifts $[u,v)$ of $Y$ satisfying
\begin{equation}\label{liftwindow}
                       s<u\le t<v\le p(s).
\end{equation}
index a basis of $\Ext^q_\Lambda(X,Y)$. Under dimension shifting,
the basis element for $[u,v)$ is represented by the standard map
$\phi:[t,p(s))\to[u,v)$. If $\Omega^{q-1}X=0$, the group vanishes.
In all cases,
\[
\dim_k\Ext^q(X,Y)\le 1+\dim_k\Ext^1(Y,Y).
\]
In particular, for $X,Y\in\ind\M$ the space $\Ext^n(X,Y)$ is zero or one-dimensional. In the latter case the nonzero classes have isomorphic minimal representatives upon allowing a scalar automorphism of an end term.
\end{proposition}
\begin{proof}
Apply $\Hom(-,Y)$ to $0\to[t,p(s))\to P_s\to[s,t)\to0$. Dimension shifting identifies $\Ext^q(X,Y)$ with
\begin{equation}\label{extquot}
\Hom([t,p(s)),Y)\big/\operatorname{im}\big(\Hom(P_s,Y)\longrightarrow\Hom([t,p(s)),Y)\big).
\end{equation}
An overlap to $[u,v)$ exists for $u\le t<v\le p(s)$ and extends to $P_s$ exactly when $u\le s$. Each restriction is zero or its corresponding basis vector. This gives \eqref{liftwindow} including the case $t=p(s)$.

In the linear case the target has a single lift. In the cyclic case,
suppose that $e\ge2$ lifts satisfy \eqref{liftwindow}, and choose the
one, $[u,v)$, with least starting index. Every other lift $[u+hN,v+hN)$ has $h>0$. Then
\[
 u<u+hN\le t<v<v+hN\le p(s)\le p(u).
\]
For $q=1$ and source $Y=[u,v)$, these inequalities put each
of the other $e-1$ lifts in the window for $\Ext^1(Y,Y)$.
This proves the bound. If $Y\in\M$, rigidity gives $\Ext^1(Y,Y)=0$.
Any two nonzero elements of a one-dimensional extension space differ
by a scalar automorphism of $Y$. After this change of endpoint, apply
Lemma~\ref{minimalrep}.
\end{proof}

\paragraph{Recognizing the marking on the surface.}
Write $W_q(I,J)$ for the set of lifts in \eqref{liftwindow}, empty if the preceding syzygy vanishes. A subset $D$ of all allowed arcs gives an $n$-cluster tilting subcategory precisely when it equals both sets
\[
\{I:W_q(I,J)=\varnothing\ \forall J\in D,\ 1\le q<n\},
\qquad
\{I:W_q(J,I)=\varnothing\ \forall J\in D,\ 1\le q<n\}.
\]
Indeed these are the two perpendiculars in \eqref{ct}, and $\add D$ is functorially finite since there are finitely many indecomposable intervals. For an accepted marking the auxiliary arcs $K\in\K_n$ are exactly the unmarked arcs with $W_q(K,J)=\varnothing$ for every $J\in D$ and $1\le q\le n-2$. Together with Lemma~\ref{approxlem}, this determines the
closure rules in Theorem~\ref{mainthm} from the endpoints of the arcs.

\subsection{Pullback, pushout and their middle terms}
\begin{proposition}[Yoneda pullback and pushout on arcs]\label{transport}
Choose the class in \eqref{liftwindow} represented by $\phi$. For a standard map $g:Y\to Z$, align its source with $[u,v)$ and write its target as $[w,z)$. The pushout $g_*[\phi]$ is the basis element labelled by this lift of $Z$ if $s<w$ and $t<z$, and is zero otherwise.

For pullback along a standard map $f:X'\to X$, use the lifts
of the source and target of $f$ and perform the following operation
$q$ times. Replace an aligned overlap $[c,d)\to[a,b)$ by
\[
[d,p(c))\longrightarrow[b,p(a))\qquad\text{if }d<p(a),
\]
and by zero otherwise. A zero overlap remains zero at all
subsequent steps. Align the final target $\Omega^q X$ with the
source of $\phi$, translating the lift of $Y$ by the same amount
if necessary. The class of $\phi\circ\Omega^q f$ in
\eqref{extquot} for $X'$ is $f^*[\phi]$. Extend the two rules by
linearity and additivity to maps between direct sums.
\end{proposition}
\begin{proof}
Pushout is postcomposition in \eqref{extquot}. The overlap $g\phi$ survives as a map precisely when $t<z$. A surviving map extends over $P_s$ precisely when $w\le s$. For pullback, lift $f$ to the standard map $P_c\to P_a$ taking
the top vector to the vector at integer position $c$ in $P_a$. Restricting to the two kernels gives the asserted overlap since $b\le d$ and $p(a)\le p(c)$. Iterating gives a comparison of projective resolutions. The induced map on the quotient is precomposition with this comparison, hence is the Yoneda pullback. In particular the two endpoint operations commute.
\end{proof}

\begin{proposition}[Recovering the middle terms after moving an endpoint]\label{movemiddle}
Let \eqref{yon} represent $\xi\in\Ext^n_\Lambda(X,Y)$, with last
map $e:E_1\to X$, and let $f:X'\to X$ be a map in $\M$. Form the
ordinary pullback
\[
 B=X'\times_XE_1=\ker\big((f,-e):X'\oplus E_1\to X\big).
\]
Compose a right $\M$-approximation of $B$ with the projection to
$X'$ and discard redundant source summands to obtain a right
minimal map $a:A\to X'$. Complete $a$ by the minimal approximations
of $\ker a$ in Proposition~\ref{cutprop}, and denote the left end
of this completion by $Y_0$. Then $Y\cong Y_0\oplus C$ for some $C$.
Adjoining the identity complex on $C$ at the left gives the middle
terms of a minimal representative of $f^*\xi$, up to isomorphism.

Dually, for $g:Y\to Z$ form the cokernel of
$(i,-g):Y\to E_n\oplus Z$, where $i:Y\to E_n$ is the first map.
Compose its structure map from $Z$ with a left $\M$-approximation.
After discarding redundant target summands, complete the resulting
map by a minimal $n$-cokernel and restore the unused summand of
$X$ by an identity at the right.
\end{proposition}
\begin{proof}
For $T\in\M$ the contravariant defect of \eqref{yon} is the cokernel of $\Hom(T,e)$ (see \cite{JassoKvamme,Defect}). The map $h\mapsto h^*\xi$ embeds this cokernel in $\Ext^n(T,Y)$
by the connecting-map argument in Lemma~\ref{minimalrep}. Hence, for
$h:T\to X'$, one has $h^*f^*\xi=0$ exactly when $fh$ factors
through $e$. By the pullback property this is equivalent to $h$
lifting to $B$, and by approximation it is equivalent to $h$
factoring through $a$.

Take a minimal representative of $f^*\xi$. Its last map has the same factorization property. Its last map is right minimal. Indeed, a redundant summand of
its domain lies in the last kernel, and its inclusion lifts through
the preceding term by Lemma~\ref{reconlem}. This splits off an
internal identity, contradicting minimality since $n\ge2$.
The two last maps therefore factor through one another and are
isomorphic over $X'$. Lemma~\ref{reconlem} identifies the successive maps onto kernels as right approximations. Redundancy at an interior stage would again split an internal identity. At the leftmost stage a redundant summand gives precisely the stated endpoint identity. Krull--Schmidt uniqueness determines $C$. The dual argument gives pushout.
\end{proof}
\paragraph{A diagram with the prescribed endpoint maps.}
Let $\eta$ be the completion of $a$ before the identity on $C$
is restored, and let $u:Y_0\to R_{n-2}$ be its first arrow. Choose a
lift $A\to B$ of $a$. Its composite $A\to B\to E_1$ starts a chain
map $\eta\to\xi$ over $f$. At each earlier stage
Lemma~\ref{reconlem} supplies the next lift. Write $b:Y_0\to Y$ for
the induced map at the left end, so that $b_*[\eta]=f^*\xi$.
Push $u$ out along $b$ in $\operatorname{mod}\Lambda$, replacing
$R_{n-2}$ by
\[
          (R_{n-2}\oplus Y)/\operatorname{im}(u,-b).
\]
This operation fixes the left endpoint and gives a morphism of
exact complexes with endpoint maps $1_Y$ and $f$.

To see that the new middle term belongs to $\M$, identify the
minimal representative in the proof of Proposition~\ref{movemiddle}
with $\eta$ plus a left endpoint identity, over $X'$. This identifies
$Y_0$ with a summand of $Y$ by a split inclusion $b_0$ satisfying
$(b_0)_*[\eta]=f^*\xi$. Therefore $(b-b_0)_*[\eta]=0$. The
connecting map for $u$, followed by dimension shifting through the
remaining terms of $\eta$, shows that $b-b_0$ extends across $u$.
Here the dimension shifts are injective by
$\Ext^j_\Lambda(\M,Y)=0$ for $1\le j<n$. The extension gives a
triangular change of basis in $R_{n-2}\oplus Y$ identifying the
pushouts along $b$ and $b_0$. The latter has middle term
$R_{n-2}\oplus C$.

The mapping cone of the resulting chain map is exact. Splitting
off the identity at $Y$ gives the cone of the truncated diagram.
It is an exact sequence of $n+2$ objects of $\M$, so its first $n$
maps form an $n$-kernel of the last. This is an $n$-pullback in
the sense dual to \cite[Definition~2.11]{Jasso}. The dual construction
gives an $n$-pushout.

\subsection{Moving a rectangle in the linear family}
For $\Gamma_m=k(1\to\cdots\to m)/J^{m-1}$ with $m\ge4$ put
$d=m-1$, $x_i=[1,i+1)$ and $y_i=[i+1,m+1)$ for $1\le i\le d$.
Set $\M=\add(\Gamma_m\oplus D\Gamma_m)$, where $D$ denotes $k$-duality.

\begin{proposition}[The linear rectangle]\label{linear}
The subcategory $\M$ is $2$-cluster tilting. Its reduced indecomposable
nonsplit $2$-exact sequences are precisely the rectangles
\[
 0\to y_j\to y_i\to x_j\to x_i\to0,\qquad 1\le i<j\le d.
\]
\end{proposition}
\begin{proof}
All $x_i$ are injective and all $y_j$ projective. The only possible
first extensions within the marking therefore go from $x_i$ to $y_j$,
and \eqref{liftwindow} rules them out since $m+1>p(1)=m$.
The unmarked intervals are exactly the $K=[i+1,j+1)$ with
$1\le i<j\le d$.
The same test gives $\Ext^1(x_i,K)\ne0$ and $\Ext^1(K,y_j)\ne0$,
which verifies both perpendiculars. Finite representation type gives
functorial finiteness. By Lemma~\ref{approxlem}, the minimal right and left approximations
of $K$ are $y_i\twoheadrightarrow K$ and $K\hookrightarrow x_j$,
respectively. Their kernel and cokernel are $y_j$ and $x_i$.
Theorem~\ref{mainthm} now gives the list.
\end{proof}
In Figure~\ref{fig:lin} one has $m=6$, $i=2$, $j=4$. The sequence
$0\to y_4\to y_2\to x_4\to x_2\to0$ gives both the $2$-kernel of the
last map and the $2$-cokernel of the first.

\begin{proposition}[Sliding a rectangle]\label{slides}
Write $\xi_{ij}\in\Ext^2(x_i,y_j)$ for the rectangle with $i<j$, using standard overlap maps. For $h\ge i$ and $t\le j$ in $\{1,\ldots,d\}$ let $q_{hi}:x_h\to x_i$ be the standard quotient and $b_{jt}:y_j\to y_t$ the standard inclusion. Then
\begin{equation}\label{slideformula}
 (b_{jt})_*(q_{hi})^*\xi_{ij}
 =\begin{cases}\xi_{ht},&h<t,\\0,&h\ge t.\end{cases}
\end{equation}
Thus moving the left side inward realizes pullback, and moving the right side inward realizes pushout. The moved rectangle gives all four terms whenever it has positive width.
\end{proposition}
\begin{proof}
For $i\le h<j$ the following diagram commutes on every common layer:
\[
\begin{array}{ccccccccc}
0\to& y_j &\to& y_h &\to& x_j &\to& x_h &\to0\\
 &\Vert &&\downarrow b_{hi}&&\Vert &&\downarrow q_{hi}\\
0\to& y_j &\to& y_i &\to& x_j &\to& x_i &\to0 .
\end{array}
\]
Its endpoint maps identify the upper class with $(q_{hi})^*\xi_{ij}$. For $h<t\le j$ the four maps $(b_{jt},1_{y_h},q_{jt},1_{x_h})$ give a morphism from the upper extension to the rectangle $(h,t)$. Hence the latter represents the pushout. If $h\ge t$, the target group $\Ext^2(x_h,y_t)$ vanishes by \eqref{liftwindow}: for $h<d$ the relevant first syzygy is $[h+1,m)$, and the lift of $y_t$ must start strictly after $h+1$. For $h=d$ the source is projective.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\foreach \offset/\leftcol/\rightcol/\tagname in {0/2/4/{\xi_{24}},4.8/3/4/{q_{32}^*\xi_{24}=\xi_{34}},9.6/3/3/{(b_{43})_*\xi_{34}=0}}{
\begin{scope}[xshift=\offset cm]
\draw[gray!65] (0,0)--(2.8,0) (0,.85)--(2.8,.85);
\pgfmathsetmacro{\xl}{.7*(\leftcol-1)}
\pgfmathsetmacro{\xr}{.7*(\rightcol-1)}
\ifnum\leftcol<\rightcol
\fill[nblue!10] (\xl,0) rectangle (\xr,.85);
\draw[nblue,thick] (\xl,0) rectangle (\xr,.85);
\else
\draw[nred,very thick] (\xl,0)--(\xl,.85);
\fi
\foreach \j in {1,...,5}{
\pgfmathsetmacro{\xx}{.7*(\j-1)}
\ifnum\j<5 \fill (\xx,.85) circle(1pt);\node[above] at (\xx,.85) {$x_{\j}$};
\else \draw (\xx,.85) circle(1.5pt);\fi
\ifnum\j>1 \fill (\xx,0) circle(1pt);\node[below] at (\xx,0) {$y_{\j}$};
\else \draw (\xx,0) circle(1.5pt);\fi}
\node at (1.4,-.73) {$\tagname$};
\end{scope}}
\draw[->,thick] (3.2,.43)--(4.4,.43);
\draw[->,thick] (8,.43)--(9.2,.43);
\end{tikzpicture}
\caption{The strip for $d=5$. Pulling the rectangle $(2,4)$ back along $x_3\to x_2$ leaves $(3,4)$. Pushing out along $y_4\to y_3$ then gives the zero class. The open circles correspond to the projective-injectives $x_5$ and $y_1$.}\label{fig:slide}
\end{figure}

For the first slide in Figure~\ref{fig:slide}, the cut $B=x_3\times_{x_2}x_4$ in Proposition~\ref{movemiddle} decomposes as $x_4\oplus[3,4)$, since $q_{42}=q_{32}q_{43}$. Its projection to $x_3$ is $q_{43}$ on the first summand and the inclusion on the second. The right approximation of $[3,4)$ comes from $y_2$. Its map to $x_3$ lifts through $q_{43}$ by projectivity, so the minimal last arrow is $q_{43}$. The new kernel $[4,5)$ has right approximation $y_3\twoheadrightarrow[4,5)$ with kernel $y_4$. This recovers the representative of $\xi_{34}$ term by term.

\begin{proposition}[Width and defect]\label{defectrect}
The contravariant defect $D_{ij}$ of $\xi_{ij}$ has
\[
D_{ij}(x_h)=
\begin{cases}k,&i\le h<j,\\0,&\text{otherwise},\end{cases}
\qquad D_{ij}(y_h)=0.
\]
Thus the width $j-i$ counts the indecomposable objects in its support. Up to isomorphism, the $2$-almost split sequences in $\M$ are the
rectangles of width one.
\end{proposition}
\begin{proof}
Take the cokernel of $\Hom(-,x_j)\to\Hom(-,x_i)$. For $h<i$ we have $\Hom(x_h,x_i)=0$. For $h\ge i$ this space
is spanned by $q_{hi}$, which factors through $x_j\to x_i$ exactly
when $h\ge j$. All $y_h$ are projective. For $j=i+1$ the final arrow is right almost split because $\operatorname{End}(x_i)=k$ and every map from another indecomposable lifts. For the dual assertion, maps $y_j\to y_h$ with $h<j$ factor through $y_i$, maps to the injectives $x_h$ extend, and $\operatorname{End}(y_j)=k$. Thus the first map is left almost split. The maps are radical, giving the $2$-almost split property \cite{JassoKvamme}. For $j>i+1$ the non-retraction $q_{i+1,i}$ fails to lift. Proposition~\ref{linear} exhausts the elementary extensions.
\end{proof}
For $m=6$, from $\{x_2,y_4\}$ no width-one rectangle can be completed. The width-two rectangle in Figure~\ref{fig:slide} adds $y_2$ and $x_4$. Thus allowing only the $2$-almost split sequences can change the generated subcategory.

\section{One indecomposable endpoint and relative higher Auslander--Reiten translation}
\label{rel:section}

Let $\Lambda$ be a finite-dimensional $k$-algebra and let $\M$ be an
$n$-cluster tilting subcategory of $\operatorname{mod}\Lambda$, with
$n\ge2$. Let
$\U\subseteq\M$ be full, additive, closed under summands and
$n$-extension closed. Fix an indecomposable $X\in\U$ and assume that
\begin{equation}\label{rel:dimension}
   \dim_k\Ext^n_\Lambda(X,Y)\leq 1\qquad (Y\in\ind\U).
\end{equation}
Write $F_X=\Ext^n_\Lambda(X,-)|_{\U}$, and let
$\mathcal T_X(\U)$ consist of the isomorphism classes of indecomposables
$Y\in\U$ for which $F_X(Y)\ne 0$. On this set put
\begin{equation}\label{rel:order}
 Y\preceq_X Z
 \quad\Longleftrightarrow\quad
 \text{some }g:Y\longrightarrow Z\text{ induces }F_X(g)\ne 0 .
\end{equation}
The identity of $Y$ gives reflexivity. For transitivity, compose
two maps witnessing the relation. The induced linear maps are
isomorphisms between one-dimensional spaces, so their composite
is nonzero. For antisymmetry, suppose
$Y\preceq_X Z\preceq_X Y$. The composite of the two chosen maps acts
invertibly on $F_X(Y)$. If $Y$ and $Z$ were nonisomorphic, the composite
would be in the radical of the finite-dimensional local endomorphism
algebra of $Y$. Its nilpotence contradicts this action. Hence
\eqref{rel:order} is a partial order.

\begin{theorem}[Normal form at a fixed indecomposable right endpoint]
\label{rel:normal}
Assume \eqref{rel:dimension}. Write $Y=\bigoplus_{i=1}^t Y_i^{m_i}$
with the $Y_i$ pairwise nonisomorphic. For a class
$\xi\in \Ext^n_\Lambda(X,Y)$ write
$\xi_i\in F_X(Y_i)^{m_i}$ for its component vector. The orbit of
$\xi$ under automorphisms of $Y$ is determined precisely by the
$\preceq_X$-minimal elements of $\{Y_i:\xi_i\ne 0\}$. After fixing
one generator in each nonzero $F_X(Y_i)$, an orbit representative has
a single copy of that generator at each minimal element and zero in all
other coordinates.

Consequently the reduced nonsplit admissible complexes in $\U$ with
right endpoint isomorphic to $X$, up to isomorphism of complexes, are
in bijection with the nonempty finite sets of pairwise incomparable
elements of $\mathcal T_X(\U)$. The left endpoint for such a set $A$
is $\bigoplus_{Y_i\in A}Y_i$. Each such complex is indecomposable.
There is a dual statement with the left endpoint fixed.
\end{theorem}

\begin{proof}
A scalar change of basis among the $m_i$ copies of $Y_i$ puts each
nonzero $\xi_i$ in its first coordinate. If $\xi_j\ne0$ and $Y_j$ is
not minimal among the nonzero positions, choose a minimal one
$Y_i\preceq_X Y_j$. By \eqref{rel:order} there is a map $g:Y_i\to Y_j$
carrying the surviving coordinate at $i$ to a nonzero multiple of the
one at $j$. An elementary automorphism of $Y$, with off-diagonal entry
a scalar multiple of $g$ between these two copies, kills the coordinate
at $j$ and fixes all the other coordinates. Finally rescale at the
minimal positions. Conversely, for any endomorphism $u$ of $Y$, each
nonzero coordinate of $u_*\xi$ lies above a nonzero coordinate of
$\xi$. It follows that
$\uparrow\!\operatorname{supp}(u_*\xi)\subseteq
\uparrow\!\operatorname{supp}(\xi)$ in $\mathcal T_X(\U)$.
For an automorphism, apply the same inclusion to $u^{-1}$ to obtain
equality. The minimal elements of this upward closure are precisely
the minimal elements of the support.

With the endpoints fixed, the internally minimal representative is
unique up to isomorphism and is a direct summand of every representative
of its class \cite[Proposition~2.6]{AugustEtAl}. Since $\U$ is extension
closed and summand closed, this representative has all terms in
$\U$. A zero coordinate at the left endpoint is realized by adjoining
the two-term identity complex on that summand at the left. Conversely,
such an identity summand gives a zero coordinate after changing the
decomposition of the endpoint. On the direct sum indexed by $A$, the
orbit calculation excludes any such cancellation: the nonzero
positions are pairwise incomparable and each has multiplicity one.
Nor can a nonzero class lose a summand at its indecomposable right
endpoint. The resulting internally minimal representative is therefore
reduced. It is indecomposable, since in any decomposition all but one
summand would have zero right endpoint, hence zero Yoneda class and
zero reduced part. Every reduced nonsplit complex is recovered this
way. An automorphism of $X$ acts invertibly on each $F_X(Y_i)$ and
preserves the nonzero positions, so allowing it makes no additional
identifications.
\end{proof}

\begin{theorem}[Relative translation by endpoint maps]
\label{rel:translation}
Assume \eqref{rel:dimension} and that $\U$ is precovering in $\M$.
Then $X$ is relatively $n$-projective if and only if
$\mathcal T_X(\U)$ is empty. Otherwise $\mathcal T_X(\U)$ has a
greatest element $Y_X$, and the relative $n$-almost split sequence
ending at $X$ has left endpoint
\[
                       \tau_{n,\U}X \simeq Y_X .
\]
Its reduced complex is the one indexed by $\{Y_X\}$ in
Theorem~\ref{rel:normal}.
\end{theorem}

\begin{proof}
The induced extension bifunctor is $\Ext^n_\Lambda|_{\U^{\mathrm{op}}\times\U}$,
so its vanishing on $(X,\U)$ gives the projectivity assertion.
If it does not vanish, Fedele's existence theorem
\cite[Theorem~5.15]{fedele} supplies a relative $n$-almost split
sequence $\alpha$ ending at $X$ with indecomposable left endpoint
$Y_X$. Its class is nonzero. Given $Y\in\mathcal T_X(\U)$, choose a
nonzero $\xi\in F_X(Y)$ and represent it by an admissible sequence
$\delta$ in $\U$. The last arrow of $\delta$ is a non-retraction, so
it factors through the last arrow of $\alpha$. This factorization and
$1_X$ extend to a chain map $\delta\to\alpha$: at each preceding term
the required map is killed by the next differential of $\alpha$, and
the $n$-kernel property yields its lift. If $g:Y\to Y_X$ is the left
endpoint map, Yoneda naturality gives $g_*\xi=[\alpha]\ne0$.
Thus $Y\preceq_X Y_X$ for every $Y$. The almost split sequence is
reduced, so its isomorphism class follows from Theorem~\ref{rel:normal}.
\end{proof}

For a Nakayama algebra as in Proposition~\ref{liftthm},
\eqref{rel:dimension} holds at every indecomposable $X\in\M$.
Every such $\U$ is precovering since it has a finite additive
generator. Proposition~\ref{transport} computes $F_X(g)$ on the
standard overlap maps. Linearity makes those maps sufficient for
testing \eqref{rel:order}. Thus both the normal form and the relative
translate can be determined from the interval modules. Fedele's
theorem gives the general existence and cover characterization;
Theorem~\ref{rel:translation} describes the endpoint using the
restricted Yoneda action.

\begin{example}[Changing the translate over $\Gamma_6$]
\label{rel:gamma-six}
Let $\Gamma_6=k(1\to\cdots\to 6)/J^5$, with $x_i=[1,i+1)$ and
$y_i=[i+1,7)$ for $1\leq i\leq5$, as in
Proposition~\ref{linear}. For $X=x_2$ the active targets in $\M$ are
$y_3,y_4,y_5$. The inclusions and their pushouts give
\[
             y_5\preceq_{x_2} y_4\preceq_{x_2} y_3,\qquad
             \tau_{2,\M}x_2\simeq y_3.
\]
Indeed, for $2<t\le j$ the inclusion $y_j\to y_t$ sends the
rectangle class $\xi_{2j}$ to $\xi_{2t}$. For example, on the fixed
left endpoint $y_3\oplus y_4$ let $(a,b)$ denote the coefficients of
$\xi_{23}$ and $\xi_{24}$. The automorphism with off-diagonal entry
$c(y_4\to y_3)$ sends $(a,b)$ to $(a+cb,b)$. Up to left endpoint
automorphisms the three possibilities are $(0,0)$, $(1,0)$ and
$(0,1)$. In the last case the fixed-end minimal representative is the
rectangle $\xi_{24}$ together with the identity on $y_3$ at the left.

Now put $\U=\add(x_2\oplus y_2\oplus x_4\oplus y_4)$. The only
reduced nonsplit indecomposable ambient rectangle with both endpoints
in $\U$ is
\[
          0\longrightarrow y_4\longrightarrow y_2
           \longrightarrow x_4\longrightarrow x_2\longrightarrow0 .
\]
All its terms are retained, so $\U$ is $2$-extension closed by
Theorem~\ref{mainthm} and Proposition~\ref{linear}. Thus $\mathcal T_{x_2}(\U)=\{y_4\}$. The displayed rectangle is therefore
the relative $2$-almost split sequence and $\tau_{2,\U}x_2\simeq y_4$.
Its last map fails to be right almost split in $\M$: the non-retraction
$x_3\to x_2$ does not factor through $x_4\to x_2$, since
$\Hom_{\Gamma_6}(x_3,x_4)=0$.
\end{example}

\subsection{Splicing ordinary almost split sequences}\label{sec:ar-splice}
\begin{proposition}[Splicing ordinary almost split sequences]\label{ar-splice}
Suppose that the ordinary Auslander--Reiten quiver of $\Lambda$ has no
arrow whose source and target both lie outside $\M$, including a loop.
For each $K\in\K_n$, the elementary sequence $\delta_K$ is obtained
by splicing the almost split sequence starting at $K$ with the $n-1$
almost split sequences ending at $\tau^jK$ for $0\le j\le n-2$.
Its left and right ends are $\tau^{n-1}K$ and $\tau^{-1}K$, respectively,
and it is $n$-almost split in $\M$.
\end{proposition}
\begin{proof}
Every indecomposable $U$ outside $\M$ is nonprojective and noninjective.
Write the two ordinary almost split sequences at $U$ as
\[
 0\to\tau U\to B_U\to U\to0,\qquad
 0\to U\to C_U\to\tau^{-1}U\to0.
\]
Each indecomposable summand of $B_U$ admits an irreducible map to $U$,
and each summand of $C_U$ receives one from $U$. The quiver hypothesis
therefore puts both middle terms in $\M$. Since $U$ has no summand
in $\M$, every map from an object of $\M$ to $U$ factors through
$B_U\to U$ by the right almost split property. Dually every map
from $U$ to an object of $\M$ factors through $U\to C_U$. Both
approximations are minimal.

Start the construction of Theorem~\ref{mainthm} at $K_0=K$. While
$K_j$ lies outside $\M$, its next kernel is $K_{j+1}=\tau K_j$ up to
isomorphism. If some $K_j$ belonged to $\M$ for $j\le n-2$, its
minimal right approximation would be an isomorphism, and all subsequent
kernels, including $Y_K$, would vanish. This contradicts
$[\delta_K]\ne0$. Thus in \eqref{delta} we have
\[
  R_j\simeq B_{\tau^jK}\ (0\le j\le n-2),\qquad
  L_K\simeq C_K,\qquad
  (Y_K,X_K)\simeq (\tau^{n-1}K,\tau^{-1}K).
\]
The first and last maps are left and right almost split in the ambient
category, and retain these properties in the full subcategory $\M$.
The splice is reduced and admissible by Theorem~\ref{mainthm}, hence
$n$-almost split \cite[Section~3]{Iyama}.
\end{proof}

\begin{example}[A branch with two middle summands]\label{ar-branch}
Let $Q$ have arrows $1\to2$, $2\to3\to5$ and $2\to4\to6$.
Write $P_i$ and $S_i$ for the indecomposable projective and simple at $i$.
At vertex $2$ the projective $P_2$ has radical $S_3\oplus S_4$,
so $kQ/J^2$ is a non-Nakayama string algebra. The three flow paths
$1\to2$, $2\to3\to5$ and $2\to4\to6$ have adjusted lengths
$2+0$, $3-1$ and $3-1$ in Vaso's criterion. The quiver is
$2$-admissible and has a $2$-cluster tilting subcategory
\cite[Definition~3.1 and Theorem~B]{Vaso}. Write $I_i$ for the indecomposable injective at $i$. The short exact
sequences through $S_2$ are
\[
 0\to P_2\to I_3\oplus I_4\to S_2\to0,\qquad
 0\to S_2\to P_1\to S_1\to0.
\]
For the first sequence take the sum of the two top projections onto
$S_2$. Its kernel is the antidiagonal at vertex $2$, mapping
isomorphically onto the one-dimensional spaces at $3$ and $4$.
This identifies the kernel with $P_2$. The second uses
$\operatorname{rad} P_1=S_2$. The first sequence is nonsplit, so
$\Ext^1_\Lambda(S_2,P_2)\ne0$ and $S_2\notin\M$. All terms of the splice
\[
 0\longrightarrow P_2\longrightarrow I_3\oplus I_4
 \longrightarrow P_1\longrightarrow S_1\longrightarrow0
\]
are projective or injective, since $S_1=I_1$. Its differentials are
radical and its last kernel is indecomposable, so it is $\delta_{S_2}$
by Theorem~\ref{mainthm}. By \cite[Theorem~A]{Vaso}, the indecomposable modules outside $\M$
are simple. Distinct simples are Hom-orthogonal and their
endomorphism rings have zero radical, so the hypothesis of
Proposition~\ref{ar-splice} holds. Thus the displayed complex is
$2$-almost split, and its endpoints $P_2,S_1$ force the three middle
summands $I_3,I_4,P_1$.
\end{example}

\FloatBarrier

\begin{corollary}[Restriction for radical-square-zero algebras]
\label{rel:radical-square}
Let $\Lambda=kQ/J^2$ and let $\M$ be $n$-cluster tilting. For an
$n$-extension closed $\U\subseteq\M$ and an ambient nonprojective
indecomposable $X\in\U$, the following alternatives hold.
If $\tau_{n,\M}X\in\U$, the ambient $n$-almost split sequence ending
at $X$ belongs to $\U$ and is also $n$-almost split there. If
$\tau_{n,\M}X\notin\U$, then $X$ is relatively $n$-projective. The
dual alternatives hold for relative $n$-injectivity.
\end{corollary}

\begin{proof}
By Vaso's Theorem~A \cite{Vaso}, every nonsimple indecomposable is
projective or injective. Thus the objects outside $\M$ are pairwise
nonisomorphic simples. The ordinary AR quiver has no arrow between
two such objects, including a loop, so Proposition~\ref{ar-splice}
applies. In particular, up to isomorphism every elementary sequence ending
at $X$ is $n$-almost split, hence isomorphic to its ambient
$n$-almost split sequence by uniqueness. If its left endpoint
belongs to $\U$, closure and fixed-end minimality put all its terms in
$\U$; fullness preserves both almost split factorization properties.
Conversely, any nonzero extension in $\U$ with right endpoint $X$
has an elementary ambient summand ending at $X$ by
Theorem~\ref{mainthm} and indecomposability of $X$. Its left endpoint
$\tau_{n,\M}X$ is a summand of the given left endpoint, hence lies
in $\U$. This proves the second alternative as well.
\end{proof}

\section{Defects and relative higher Auslander--Reiten filtrations}
\label{def:section}

Let $k$ be algebraically closed, let $\Lambda$ be a finite-dimensional
$k$-algebra, and suppose $\M=\add T$ is $n$-cluster tilting in
$\operatorname{mod}\Lambda$, where $n\geq 2$. Let $\U\subseteq\M$ be
$n$-extension closed and equip it with the induced $n$-exact structure.
For $\mathcal C\in\{\U,\M\}$, write
$h_{\mathcal C}(A)=\Hom_{\mathcal C}(-,A)$.
For an admissible sequence $\delta$ in $\mathcal C$ with last map
$e:E_1\to X$, its
\emph{contravariant defect} is
\[
 D_{\mathcal C}\delta=\operatorname{coker} h_{\mathcal C}(e)
    \quad\text{in}\quad \operatorname{mod}\mathcal C,
\]
where $\operatorname{mod}\mathcal C$ denotes the category of finitely
presented contravariant additive functors. Write
$\operatorname{Def}(\mathcal C)$ for the full subcategory of defects.
Evaluation at a basic additive generator identifies each functor
category with the module category of a finite-dimensional algebra.
Thus both are abelian length categories, and $\U$ and $\M$ have weak
kernels. Their simple functors are
$S_Z^{\mathcal C}=h_{\mathcal C}(Z)/\rad_{\mathcal C}(-,Z)$,
indexed by $Z\in\ind\mathcal C$.

\begin{theorem}[Defects under change of category]
\label{def:embedding}
Let $\delta$ be admissible in $\U$, and put $K=\ker(e)$ in
$\operatorname{mod}\Lambda$. For each $Z\in\ind\U$ one has
\[
 [D_{\U}\delta:S_Z^{\U}]=\dim_k\Ext^1_\Lambda(Z,K).
\]
The inclusion $i:\U\hookrightarrow\M$ induces a fully faithful exact
functor
\[
 L:\operatorname{Def}(\U)\longrightarrow\operatorname{Def}(\M),
 \qquad D_{\U}\delta\longmapsto D_{\M}\delta.
\]
Its image is wide in $\operatorname{Def}(\M)$. For defects $D,D'$ and
$q\geq0$ there are natural isomorphisms
\[
 \Ext^q_{\operatorname{mod}\U}(D,D')
     \simeq\Ext^q_{\operatorname{mod}\M}(LD,LD').
\]
For each $Z\in\ind\U$ that is not relatively $n$-projective, let $\alpha_Z$
denote the relative $n$-almost split sequence ending in $Z$. The ambient
defect $D_{\M}\delta$ has a filtration in which $D_{\M}\alpha_Z$ occurs
$\dim_k\Ext^1_\Lambda(Z,K)$ times. The objects $D_{\M}\alpha_Z$
are bricks, and there are no nonzero maps between those indexed by
distinct $Z$.
\end{theorem}

\begin{proof}
Applying $\Hom_\Lambda(Z,-)$ to $0\to K\to E_1\xrightarrow{e}X\to0$
identifies $(D_{\U}\delta)(Z)$ with $\Ext^1_\Lambda(Z,K)$, since
$\Ext^1_\Lambda(Z,E_1)=0$. Evaluation at $Z$ is exact, and
$\dim_k S_W^{\U}(Z)$ is one for $W\simeq Z$ and zero otherwise.
This gives the multiplicity formula.

Restriction along $i$ has a left adjoint $i_!$ on finitely presented
functors. It sends $h_{\U}(A)$ to $h_{\M}(A)$ for $A\in\U$ and is
computed by applying this rule to a projective presentation and taking
the cokernel. The augmented complex
$h_{\U}(\delta)\to D_{\U}\delta\to0$ is a projective resolution.
Applying $i_!$ gives the augmented complex
$h_{\M}(\delta)\to D_{\M}\delta\to0$, which is again exact because
$\delta$ is admissible in $\M$. Thus $i_!$ has vanishing higher left
derived functors on defects. Fullness of $i$ identifies the unit
$D\to i^*i_!D$ with an isomorphism, as one sees on the same presentation.
The long exact sequence of derived functors now gives exactness of
$L=i_!|_{\operatorname{Def}(\U)}$. Termwise adjunction on the two
projective resolutions identifies the complexes computing the stated
Ext groups. Degree zero gives full faithfulness.

Each defect category is a Serre subcategory of its functor category
\cite[Proposition~4.3]{Defect}. Full faithfulness and exactness give
closure of the essential image under
kernels and cokernels of morphisms between its objects. For an extension
between two image objects use the degree-one comparison to lift its class
to $\operatorname{mod}\U$. Its middle term is a defect by the Serre
property, proving extension closure of the image.

The simple defects in $\U$ are precisely the $S_Z^{\U}$ for which $Z$
is not relatively $n$-projective. Indeed, $\U$ has a finite additive
generator and hence is precovering in $\M$. The relative sequence
$\alpha_Z$ therefore exists \cite[Theorem~5.15]{fedele}, and its right
almost split map has defect $S_Z^{\U}$. Defects vanish on the relatively
$n$-projective objects by their lifting property. Apply $L$ to a
composition series of $D_{\U}\delta$. Full faithfulness identifies the
Hom spaces between the images of simple defects with those between the
simples themselves.
\end{proof}

\begin{theorem}[Multiplicity-free elementary defects]
\label{def:thin}
Suppose $\Lambda$ is Nakayama and $\delta_K$ is an elementary sequence
with both ends in $\U$. Put
\[
 \Sigma_{\U}(K)=\{Z\in\ind\U:\Ext^1_\Lambda(Z,K)\ne0\}.
\]
Each factor $D_{\M}\alpha_Z$, $Z\in\Sigma_{\U}(K)$, occurs exactly
once in the filtration of Theorem~\ref{def:embedding}. Moreover
\[
 \operatorname{End}_{K^b(\U)}(\delta_K)\simeq k.
\]
Here the endomorphisms of the underlying complex are taken modulo chain
homotopy, with no endpoint fixed.
\end{theorem}

\begin{proof}
Extension closure and minimality place all terms of $\delta_K$ in $\U$.
Its last kernel $K$ is indecomposable by Theorem~\ref{mainthm}. With
$D=\Hom_k(-,k)$, the estimate of Proposition~\ref{liftthm} for the
opposite Nakayama algebra gives
\[
 \dim_k\Ext^1_\Lambda(Z,K)
   =\dim_k\Ext^1_{\Lambda^{\mathrm{op}}}(DK,DZ)
   \leq 1+\dim_k\Ext^1_{\Lambda^{\mathrm{op}}}(DZ,DZ)=1.
\]
The last equality uses $Z\in\M$. The multiplicity assertion follows.

Since $\delta_K$ is reduced, $h_{\U}(\delta_K)$ is a minimal projective
resolution of its defect $H=D_{\U}\delta_K$. If $H$ decomposed
nontrivially, uniqueness of minimal projective resolutions and the
Yoneda equivalence on projectives would decompose $\delta_K$. Hence
$H$ is indecomposable. View $H$ as a module over the endomorphism algebra
of a basic additive generator of $\U$. Its space at each vertex has
dimension at most one. An endomorphism acts by a scalar at each occupied
vertex; a nonzero arrow map equates the scalars at its ends. These
vertices are connected by the nonzero arrow maps, since a partition into disconnected components
would give a direct sum decomposition of $H$. Thus
$\operatorname{End}(H)=k$. Comparison of projective
resolutions identifies this ring with the endomorphisms of
$h_{\U}(\delta_K)$ up to homotopy, and Yoneda gives the result.
\end{proof}

The support satisfies
$\Sigma_{\U}(K)=\Sigma_{\M}(K)\cap\ind\U$.
The factors in Theorem~\ref{def:embedding} are simple in its wide image
and can have higher length in $\operatorname{Def}(\M)$.

\subsection{The $n$-exact substructures on a fixed subcategory}
Let $\Lambda$ be Nakayama and let $\U$ carry its induced structure.
Put $N_{\U}=\{Z\in\ind\U:\Ext^n_\Lambda(Z,\U)\ne0\}$ and let
$\Sigma_{\U}(K)$ denote the support in Theorem~\ref{def:thin}.

\begin{corollary}\label{def:substructures}
The $n$-exact substructures contained in the induced structure on
$\U$ are indexed, in inclusion order, by subsets $B\subseteq N_{\U}$.
An elementary sequence in $\U$ with last kernel $K$ belongs to the substructure
at $B$ precisely when
\[
   \{Z\in\ind\U:\Ext^1_\Lambda(Z,K)\ne0\}\subseteq B.
\]
If $\Lambda,D\Lambda\in\U$, this accounts for all $n$-exact
structures on the underlying additive category $\U$.
\end{corollary}
\begin{proof}
The classification of Hu, Ma, Zhang and Zhou
\cite[Corollary~4.11]{Defect} identifies the substructures with
the Serre subcategories of $\operatorname{Def}(\U)$. This is a length
category with simple objects $S_Z^{\U}$ indexed by $N_{\U}$, by
Theorem~\ref{def:embedding}. A Serre subcategory is determined by its
simple objects, and a sequence belongs to the associated substructure
precisely when its defect lies in that Serre subcategory. The
multiplicity formula now gives the support test. Defects are additive
and vanish on adjacent identity complexes, so the same test applies
summand by summand to every admissible sequence.

Under the additional hypothesis, apply the $n$-kernel property of
any intrinsic $n$-exact sequence to $\Hom_\Lambda(\Lambda,-)$.
This gives module exactness up to and including the last middle term.
The $n$-cokernel property gives injectivity on applying
$\Hom_\Lambda(-,D\Lambda)$ to the last arrow. Since $D\Lambda$ is a
cogenerator, that arrow is surjective. All such complexes are therefore
admissible for the induced structure. This proves the last assertion.
\end{proof}

For the general correspondence between intrinsic $n$-exact structures
and functor subcategories, and the existence of a unique maximal
$n$-exact structure, see \cite[Theorems~A and~B]{KlapprothMax}.
Corollary~\ref{def:substructures} describes membership in each
substructure in terms of the module $K$.

Another consequence describes the relative stable category. Let $G$ be
a basic additive generator of $\U$, let $\mathcal P$ be the relatively
$n$-projective objects, and write $[\mathcal P](G,G)$ for the ideal of
maps factoring through them. Then
\[
 \operatorname{Def}(\U)\simeq
 \operatorname{mod}\big(\operatorname{End}_\Lambda(G)/
                                    [\mathcal P](G,G)\big).
\]
Indeed, the Serre subcategory of functors vanishing on
$\mathcal P$ has precisely the simple factors just listed, and
evaluation at $G$ identifies these functors with modules over the
quotient. Every indecomposable defect comes from an elementary
sequence by decomposition of the presenting admissible complex.
By Theorem~\ref{mainthm} there are only finitely many elementary
sequences, since a Nakayama algebra has finite representation type.
The quotient algebra therefore has finite representation type.
Theorem~\ref{def:thin} shows that its indecomposables have dimension at
most one at each primitive idempotent.

\subsection{Comparison with higher Auslander algebras of type $A$}
\begin{example}[A defect of multiplicity two]
\label{def:d4}
Take the higher Auslander algebra $\Lambda=A_5^2$ and its standard
$2$-cluster tilting subcategory. In the notation of
\cite[Theorems~3.4 and 3.6]{ot} the marked objects correspond to triples in
$\{1,\ldots,9\}$ with consecutive coordinates differing by at least two.
The projective labels have first coordinate one, and each $\Ext^2$
between indecomposable marked objects has dimension at most one.
Consider the nonprojective labels
\[
 C=(2,5,8),\qquad B_1=(3,5,8),\quad B_2=(2,6,8),\quad B_3=(2,5,9).
\]
For labels $i=(i_0,i_1,i_2)$ and $j=(j_0,j_1,j_2)$ the Hom space
from $i$ to $j$ has dimension one exactly when
\[
 i_0\le j_0<i_1-1,\qquad i_1\le j_1<i_2-1,\qquad i_2\le j_2.
\]
It vanishes otherwise. Each $C\to B_i$ increases a single coordinate
by one, so there is no intermediate label through which a nonzero
composite could factor. Distinct leaves are incomparable, and the
endomorphism ring at each of the four labels is $k$. Quotienting $\M$
by all maps through sums of the remaining indecomposables thus gives
the additive category on the three arrows $C\to B_i$. Since all
projective labels have been killed, the quotient functor factors
through the projectively stable category $\underline{\M}$.

On this quotient take the contravariant functor $H$ with $H(C)=k^2$,
$H(B_i)=k$, and arrow maps the inclusions of
$k(1,0),k(0,1),k(1,1)$. An endomorphism preserving all three lines is
scalar, so $H$ remains indecomposable after inflation to $\M$. Its
multiplicity at $S_C^{\M}$ is two.

Every finitely presented functor on
$\underline{\M}$ is realized by an ambient defect (see also
\cite[Thm.~3.2 and Prop.~3.9]{DemonetLiu}). Choose a presentation by stable
representables, lift its presenting morphism to $a:A\to X$ in $\M$,
and append a projective cover $p:P\to X$. At each marked object the
image of $h_{\M}(a,p)$ is the sum of the maps factoring through $a$
and the maps to $X$ factoring through a projective. Thus the
epimorphism $(a,p)$ presents the inflated functor. Complete its kernel
by $n-1$ successive right $\M$-approximations. These are epic since
$\M$ contains the projectives. At each step approximation gives
vanishing in degree one against $\M$, and dimension shifting gives
vanishing in the next degrees; the terminal kernel belongs to $\M$
by the cluster tilting equality. This realizes the functor as a defect.
After cancellation of adjacent identity complexes, $h_{\M}$ gives a
minimal projective resolution. A decomposition of the reduced sequence
would decompose this resolution. Every nonzero reduced summand has
nonzero defect, since a bounded exact complex of projectives is
contractible. Thus the indecomposable functor $H$ gives an elementary
sequence with the stated multiplicity.
\end{example}

\begin{example}[A non-Nakayama algebra with multiplicity-free defects]
\label{def:a3}
For $A_3^2$ the four nonprojective marked triples are
$(2,4,6),(2,4,7),(2,5,7),(3,5,7)$. The Hom criterion
\cite[Thm.~3.6]{ot} gives a single arrow between each successive pair
in this order, zero composites of two arrows, and no map from these
objects to a projective. The stable endomorphism algebra of a basic additive generator is
therefore $k\vec A_4/J^2$, up to passage to the opposite algebra. Its indecomposables are simple or
uniserial of length two. By the defect realization above all
elementary defects are multiplicity-free, and length two occurs.
\end{example}

\subsection{Stable transport and Brauer tree algebras}
\label{def:stable-section}

\begin{proposition}[Transport through a stable triangle equivalence]
\label{def:stable}
Let $A,B$ be finite-dimensional self-injective $k$-algebras and let
$F:\underline{\operatorname{mod}}\,A\to
\underline{\operatorname{mod}}\,B$ be a $k$-linear triangle equivalence.
For full additive summand-closed subcategories containing all projectives,
the assignment
\[
 \mathcal V\longmapsto
 \mathcal V'=\{Y\in\operatorname{mod}B:
       \underline Y\simeq F(\underline X)\text{ for some }X\in\mathcal V\}
\]
preserves $n$-rigidity and closure under ambient Yoneda $n$-extensions,
in both directions. It carries $n$-cluster tilting subcategories to
$n$-cluster tilting subcategories. For corresponding markings it
identifies the inclusion-ordered families of $n$-extension closed
subcategories containing the projectives. Whenever the hypotheses of
Theorem~\ref{rel:translation} hold, it carries the relative translates to
each other in the stable categories.
\end{proposition}

\begin{proof}
Stable isomorphism matches the nonprojective summands of modules, so
$F^{-1}$ supplies the inverse assignment. The isomorphisms
$\Ext^q(X,Y)\simeq\underline{\Hom}(X,\Sigma^qY)$ for $q>0$
intertwine products and both endpoint actions under $F$. This proves
the rigidity assertion and transports both perpendicular equalities.
To transfer functorial finiteness, pass an approximation to the stable
category, apply $F$, and lift the resulting morphism to the module category.
For a right approximation, append a projective cover of the target
to account for maps factoring through a projective. Dually, append an
injective envelope of the source to a left approximation. The added
modules belong to $\mathcal V'$ by self-injectivity. Thus both lifted maps are approximations.

To verify closure, fix actual endpoints in $\mathcal V'$ and take the
inverse image of an $n$-extension class under the stable Ext
identification. Choose an exact representative in $\mathcal V$ and
split it at its successive images into $n$ short exact sequences.
Transport their triangles by $F$. Choose module representatives of the
intermediate images, using the prescribed modules at the two ends.
Each transported degree-one class is represented by a short exact
sequence on these representatives. Its middle term is stably isomorphic
to the transported middle term, by uniqueness of a cone for the
connecting map, and hence belongs to $\mathcal V'$. Splicing yields the
prescribed class by compatibility with Yoneda products. Applying the
argument to $F^{-1}$ gives reflection of closure. Finally, the
characterization in Theorem~\ref{rel:translation} uses positive Ext and
the nonzero actions of endpoint morphisms. Those actions factor through
the stable categories and are preserved by $F$.
\end{proof}

\begin{corollary}[Brauer trees]
\label{def:brauer}
Let $B$ be a finite-dimensional self-injective algebra whose stable
module category is $k$-linearly triangle equivalent to that of a
self-injective Nakayama algebra. This holds for Brauer tree algebras.
For indecomposable $X,Y$ and $q\geq1$,
\[
 \dim_k\Ext_B^q(X,Y)\leq
  1+\min\{\dim_k\Ext^1_B(X,X),\dim_k\Ext^1_B(Y,Y)\}.
\]
Every $n$-extension closed subcategory of a chosen $n$-cluster tilting
subcategory satisfies the dimension condition of
Theorem~\ref{rel:translation}. Its elementary sequences have
multiplicity-free defects and are bricks in its bounded homotopy
category, including for subcategories omitting projectives.
\end{corollary}

\begin{proof}
For nonprojective indecomposables choose indecomposable nonprojective representatives of their
images under a stable equivalence with the Nakayama algebra. The stable
equivalence identifies the positive Ext groups. Proposition~\ref{liftthm} and its opposite-algebra version give
the two bounds. If either argument is projective, positive Ext vanishes by self-injectivity. Such a $B$ has finite representation
type, since its stable category has finitely many indecomposables. For
an elementary sequence in the subcategory, fullness and closure under
summands preserve reducedness and indecomposability in the marking,
so its last kernel $K$ is indecomposable by Theorem~\ref{mainthm}.
If $Z$ is indecomposable in the subcategory, its rigidity and the bound
give $\dim_k\Ext_B^1(Z,K)\leq1$. Apply Theorem~\ref{def:embedding}
and the endomorphism argument of Theorem~\ref{def:thin}. For a Brauer
tree algebra, Rickard's star theorem
\cite[Thm.~1.5]{aihara} gives a derived equivalence with the Brauer
star of the same exceptional multiplicity and number of edges. It
induces an equivalence on singularity categories, which for these
self-injective algebras are their stable module categories. The star
algebra is symmetric Nakayama.
\end{proof}

\section{Extension-closed subcategories in global dimension \texorpdfstring{$n$}{n}}
\label{even:section}

First suppose that \(n=2s\ge2\) is even. Let \(\ell\ge2\), \(m=s\ell+1\), and
\(\Phi=kA_m/J^\ell\) over an algebraically closed field. By
\cite[Theorem~3]{vasodirected}, these are, up to Morita equivalence, all
connected Nakayama algebras of global dimension \(n\) admitting an
\(n\)-cluster tilting subcategory. For these algebras the marking is
\(\M=\add(\Phi\oplus D\Phi)\). We treat odd \(n\) in
Remark~\ref{even:odd}. Number the indecomposables of \(\M\)
\(f_1,\ldots,f_{(s+1)\ell}\) as in \cite[\S7]{hjv}. A standard map
\(f_i\to f_j\) spans the Hom space if \(0\le j-i<\ell\), and all other
Hom spaces vanish. Composable standard maps have nonzero composite
exactly when the total index difference is less than \(\ell\).
Write \(F_a=\{f_{a+t\ell}:0\le t\le s\}\) for \(1\le a\le\ell\).

\begin{theorem}\label{even:classification}
For a full additive summand-closed subcategory \(\U\subseteq\M\), put
\(C=\{a:F_a\subseteq\U\}\). Then \(\U\) is \(n\)-extension closed if
and only if
\[
  1\le a<b\le\ell,\quad f_a,f_{b+s\ell}\in\U
       \quad\Longrightarrow\quad a,b\in C.
\]
When this holds, the reduced indecomposable nonsplit admissible
sequences in \(\U\), up to isomorphism of complexes, are precisely
\begin{equation}\label{even:alternating}
 \delta_{ab}\colon
 0\longrightarrow f_a\longrightarrow f_b
 \longrightarrow\cdots\longrightarrow f_{a+s\ell}
 \longrightarrow f_{b+s\ell}\longrightarrow0,
\end{equation}
for \(a<b\) in \(C\), where the terms are the ordered pairs
\((f_{a+t\ell},f_{b+t\ell})\) for \(0\le t\le s\). The indecomposables that are not relatively \(n\)-projective are
the \(f_{b+s\ell}\) for which \(b\in C\) has a predecessor in \(C\).
If \(a\) is the immediate predecessor of \(b\), then \(\delta_{ab}\)
is the relative \(n\)-almost split sequence ending at \(f_{b+s\ell}\)
and \(\tau_{n,\U}f_{b+s\ell}\cong f_a\). Dually, the indecomposables
that are not relatively \(n\)-injective are the \(f_a\) for which
\(a\in C\) has a successor in \(C\).
\end{theorem}

\begin{proof}
The alternating sequences in \eqref{even:alternating} occur in \(\M\)
as the complexes \(E(\mu)\) of \cite[\S7, before Lemma~7.4]{hjv}.
To prove exhaustiveness for arbitrary end terms, put
\(P_j=h_{\M}(f_j)\). The Hom and composition formulas identify the
category of finitely presented contravariant functors on \(\M\) with
the module category of a linearly oriented Nakayama algebra with all
paths of length \(\ell\) zero. Applying Yoneda to a reduced admissible
sequence and adjoining its contravariant defect gives a minimal
projective resolution. A decomposition of the defect decomposes this
resolution, hence the complex, since Yoneda is fully faithful on
representables. Conversely a nonzero reduced summand has nonzero
defect, since a bounded exact complex of projectives is contractible.

An indecomposable defect is uniserial, with projective cover \(P_j\).
For a reduced nonsplit sequence its minimal presentation has the form
\(P_i\to P_j\) with \(0<j-i<\ell\). Indeed, \(P_j\) is supported
at \(\max(1,j-\ell+1),\ldots,j\). The proper submodule that is the
kernel of the cover is nonzero and has a simple top, say at \(i\).
Its projective cover is \(P_i\). The kernel of \(P_i\to P_j\), when
nonzero, has top at \(j-\ell\). Iteration gives the indices in the
minimal projective resolution, starting in degree zero,
\[
  j,\ i,\ j-\ell,\ i-\ell,\ \ldots,\ j-s\ell,\ i-s\ell
\]
until an index becomes nonpositive. A reduced nonsplit sequence has
nonzero left end, so its resolution reaches degree \(2s+1\).
Consequently \(i-s\ell>0\). Combining this with \(j\le(s+1)\ell\)
gives \(i=a+s\ell\), \(j=b+s\ell\) with \(1\le a<b\le\ell\).
The successive Hom spaces are one-dimensional, so rescaling terms
identifies the differentials with the standard maps in
\eqref{even:alternating}. Thus every admissible sequence is a sum
of the displayed complexes
and adjacent identity complexes. For fixed end terms the internally
minimal representative retains the identities at the ends. Their
terms already lie in \(\U\), so the criterion follows by inspecting
the remaining summands. Reading the two ends gives the assertions
about projectives and injectives.

For \(\delta_{ab}\) the contravariant defect is one-dimensional
precisely at \(f_{h+s\ell}\) for \(a<h\le b\), and the covariant
defect is one-dimensional precisely at \(f_h\) for \(a\le h<b\).
For the first formula, evaluate the cokernel of
\(P_{a+s\ell}\to P_{b+s\ell}\). A nonzero map to \(f_{b+s\ell}\)
factors through the last differential precisely when its source
index is at most \(a+s\ell\). The covariant calculation is dual. If \(a<h<b\), membership of either \(f_h\) or
\(f_{h+s\ell}\) in \(\U\) forces \(h\in C\) by the closure criterion.
Hence for consecutive \(a,b\) the restricted defects are simple at
the two ends. The end maps are then almost split and all internal
maps are radical. An intermediate \(h\in C\) instead gives a
non-retraction \(f_{h+s\ell}\to f_{b+s\ell}\) which fails to factor
through the last differential. This distinguishes the relative almost split sequences among all
the \(\delta_{ab}\).
\end{proof}

\begin{corollary}\label{even:wide}
If \(|C|\le1\), the induced structure is split. If \(|C|\ge2\), the
additive subcategory generated by the terms of all reduced
indecomposable nonsplit admissible sequences is
\(\add(\bigcup_{a\in C}F_a)\). It is the largest nonsemisimple
\(n\)-wide subcategory of \(\M\) contained in \(\U\). Every
indecomposable outside it is relatively projective-injective.
\end{corollary}
\begin{proof}
Each complete column occurs in a pair in \eqref{even:alternating}
when \(|C|\ge2\). The union is nonsemisimple since for \(a<b\) in
\(C\) there is a nonzero radical map \(f_a\to f_b\). By
\cite[Theorem~C]{hjv}, the nonsemisimple wide subcategories are exactly
the nonsemisimple unions of complete columns. The other assertions
follow from Theorem~\ref{even:classification}.
\end{proof}

\begin{example}\label{even:four}
For \(n=\ell=4\), take
\(\U=\add\{f_1,f_3,f_5,f_6,f_7,f_9,f_{11}\}\). The complete columns
are \(1,3\), and \(f_6\) is relatively projective-injective. The
subcategory is \(4\)-extension closed and fails the periodicity
condition for being wide. Up to isomorphism, its only elementary sequence is
\[
 0\longrightarrow f_1\longrightarrow f_3\longrightarrow f_5
 \longrightarrow f_7\longrightarrow f_9\longrightarrow f_{11}
 \longrightarrow0 .
\]
The relative translate of \(f_{11}\) is \(f_1\). In the ambient
marking its translate is \(f_2\), since column \(2\) immediately
precedes column \(3\).
\end{example}

\begin{remark}\label{even:odd}
For odd \(n\ge3\), \cite[Theorem~3]{vasodirected} leaves only
\(\Phi=kA_{n+1}/J^2\) in global dimension \(n\). Numbering the arrows
\(i\to i+1\), the unique elementary sequence is
\[
 0\longrightarrow S_{n+1}\longrightarrow P_n\longrightarrow\cdots
 \longrightarrow P_1\longrightarrow S_1\longrightarrow0 .
\]
Indeed \(\M=\add(S_1\oplus S_{n+1}\oplus\bigoplus_{i=1}^nP_i)\),
the \(P_i\) are projective-injective, and the only nonzero \(n\)-extension
group between indecomposables is \(\Ext_\Phi^n(S_1,S_{n+1})=k\).
For arbitrary ends its matrix of components reduces to rank normal
form. A subcategory containing both simple ends is therefore closed
exactly when it equals \(\M\). Every subcategory omitting either end
is closed and has split induced structure.
\end{remark}

\section{Local reconstruction and the exact envelope}\label{env:section}

Let $\Lambda$ be a finite-dimensional algebra over a field and put
$\mathcal A=\operatorname{mod}\Lambda$. Fix $n\geq2$ and a full additive
subcategory $\U\subseteq\mathcal A$ closed under isomorphisms and direct
summands. We assume that $\Ext^j_\Lambda(\U,\U)=0$ for $1\le j<n$ and
that every class in $\Ext^n_\Lambda(X,Y)$ with $X,Y\in\U$ has an exact
representative in $\mathcal A$ with all terms in $\U$. An $n$-extension
closed subcategory of an $n$-cluster tilting subcategory satisfies these
conditions. They also apply when $\mathcal A$ admits no $n$-cluster
tilting subcategory, as Example~\ref{env:local-example} illustrates.

For an extension-closed full subcategory $\E$ of $\mathcal A$ with
the inherited exact structure, write $c^q_{A,B}$ for the map on Yoneda
extensions induced by inclusion. By Kvamme's realization theorem
\cite[Theorems~4.5 and~4.6]{Kvamme}, there is a unique such subcategory
$\E=\E_{\U}$, closed under additive complements, in which $\U$ is
$n$-cluster tilting and
\begin{equation}\label{env:kvamme}
 c^n_{X,Y}:\Ext^n_{\E}(X,Y)\xrightarrow{\ \sim\ }\Ext^n_\Lambda(X,Y)
 \qquad(X,Y\in\U).
\end{equation}
We call $\E_{\U}$ the exact envelope of $\U$ in $\mathcal A$.
To construct it, first take the full subcategory of objects admitting
a $\U$-coresolution of length at most $n-1$. Within this exact
subcategory, take the objects admitting a $\U$-resolution of length
at most $n-1$, with all successive kernels in the first subcategory.

In particular, consider an exact sequence of modules
\[
0\longrightarrow Y\longrightarrow U_n\longrightarrow\cdots
 \longrightarrow U_1\longrightarrow X\longrightarrow0
 \qquad(X,Y,U_i\in\U).
\]
Each internal image has a $\U$-coresolution of length at most $n-1$
given by the terms to its right. The terms to its left give a
$\U$-resolution of length at most $n-1$ whose successive kernels
are again internal images or belong to $\U$. Thus each internal image
lies in $\E$. The sequence is acyclic in $\E$, and conversely every
$\E$-acyclic sequence is exact in $\mathcal A$. This identifies the
admissible sequences of the induced $n$-exact structure on $\U$.

\subsection{Recovering the complex from its last kernel}
Suppose that $\U=\add T$. Minimal left and right $\U$-approximations
exist in $\mathcal A$. A basis of $\Hom_\Lambda(T,K)$ gives a right
approximation of $K$, and a basis of $\Hom_\Lambda(K,T)$ gives a left
one. In each case one removes redundant direct summands to obtain a
minimal approximation. For an indecomposable module $K\notin\U$, choose a minimal
left approximation $K\to L$ and put $K_0=K$. For $0\leq j\leq n-2$,
take a minimal right approximation $R_j\to K_j$ and put
$K_{j+1}=\ker(R_j\to K_j)$.

\begin{proposition}\label{env:kernel}
An indecomposable module $K\notin\U$ is the kernel of the final
deflation of a reduced indecomposable nonsplit admissible $n$-exact
sequence in $\U$ if and only if both of the following conditions hold.
\begin{enumerate}
\item $K\to L$ is injective and its cokernel $X$ belongs to $\U$;
\item each $R_j\to K_j$ is surjective, and $Y=K_{n-1}$ belongs to $\U$.
\end{enumerate}
Up to isomorphism of complexes, allowing isomorphisms at both ends,
there is exactly one such sequence with last kernel $K$. It is
\[
0\longrightarrow Y\longrightarrow R_{n-2}\longrightarrow\cdots
 \longrightarrow R_0\longrightarrow L\longrightarrow X\longrightarrow0 .
\]
For $n=2$ the list $R_{n-2},\ldots,R_0$ consists of $R_0$ alone.
\end{proposition}

\begin{proof}
The two conditions give a module-exact complex, hence an admissible
one. The sequence $0\to K\to L\to X\to0$ does not split, since $K$ is
not a summand of an object of $\U$. Splicing with the short exact
sequences $0\to K_{j+1}\to R_j\to K_j\to0$ sends its class to a nonzero
element of $\Ext^n_\Lambda(X,Y)$: the successive connecting maps are
injective by $\Ext^i_\Lambda(X,R_j)=0$ for $1\leq i<n$.

Conversely, let $K$ be the last kernel of a module-exact sequence
with terms in $\U$. Its inclusion in $U_1$ is a left approximation
because $\Ext^1_\Lambda(X,\U)=0$. Each successive surjection from a
middle term onto a kernel is a right approximation. Indeed, the
obstruction to lifting a map from $U\in\U$ lies in
$\Ext^1_\Lambda(U,H)$, where $H$ is the kernel of that surjection.
Dimension shifting along the portion of the sequence ending in $H$
embeds this group in $\Ext^i_\Lambda(U,Y)$ for some $1\leq i<n$,
which vanishes by rigidity.

A redundant target summand of the left approximation splits off an
identity at the right end. A redundant source summand $V$ of a right
approximation is a summand of its kernel. The next right
approximation lifts the inclusion of $V$ in that kernel; at the
leftmost step the kernel itself is the end term. In either case an
adjacent identity splits off. Minimal approximations are unique up to
isomorphism and commute with finite direct sums. Consequently the
remaining complex is the direct sum of the completions of the
indecomposable summands of $K$. A summand in $\U$ gives an identity in
the two middle positions adjoining $K$.

For an indecomposable $K\notin\U$ satisfying the conditions, the
minimal completion is reduced. A unit component of $R_0\to K\to L$
would give $K$ a nonzero direct summand in $\U$. A unit component
at any earlier differential would split off a source summand killed
by the next right approximation, contrary to minimality. At the
rightmost differential it would give a redundant target summand of
the left approximation. Finally, a reduced admissible complex with
zero last kernel is zero by the same cancellation. A nontrivial
decomposition of the reduced completion would therefore decompose
$K$. Taking the last kernel gives the inverse.
\end{proof}

\begin{example}\label{env:local-example}
For $n\geq2$ let $Q$ be the connected quiver
$0\rightrightarrows1\to2\to\cdots\to n+1$ and take $\Lambda=kQ/J^2$.
The Kronecker subquiver supports infinitely many indecomposables, each
of which extends by zero to $Q$. Thus $\Lambda$ is representation
infinite, which rules out an $n$-cluster tilting subcategory of
$\operatorname{mod}\Lambda$ by \cite[Theorem~A]{Vaso}. On the terminal line put
\[
 \U=\add(S_1\oplus P_1\oplus\cdots\oplus P_n\oplus S_{n+1}),
\]
where $P_i$ has top $S_i$ and radical $S_{i+1}$. Projective
resolutions on the terminal line are also projective resolutions over
$\Lambda$. On this line the $P_i$ are projective-injective and
$\Omega S_i=S_{i+1}$ for $1\leq i\leq n$. Hence $\U$ is
$n$-rigid and its only nonzero degree-$n$ group between
indecomposable endpoints is $\Ext^n_\Lambda(S_1,S_{n+1})\cong k$.
Its generator is represented by
\[
 0\to S_{n+1}\to P_n\to\cdots\to P_1\to S_1\to0 .
\]
For arbitrary endpoints only this one matrix block can be nonzero.
Rank reduction realizes the class by copies of the displayed
sequence and split summands. Thus $\U$ is $n$-extension closed; its
unique reduced indecomposable sequence has last kernel $S_2$.
\end{example}

\subsection{The first failure of extension comparison}

Let
\begin{align*}
 \mathcal P&=\{P\in\ind\U\mid\Ext^n_\Lambda(P,\U)=0\},&
 \mathcal I&=\{I\in\ind\U\mid\Ext^n_\Lambda(\U,I)=0\}.
\end{align*}
These vanishing conditions recover the projective and injective objects
of the exact envelope.

\begin{proposition}\label{env:projectives}
If $\U=\add T$, then $\E$ has enough projectives and enough injectives,
with $\operatorname{proj}\E=\add\mathcal P$ and
$\operatorname{inj}\E=\add\mathcal I$.
\end{proposition}
\begin{proof}
Every object of $\E$ admits a deflation from $\U$ and an inflation into
$\U$. An $\E$-projective is therefore a summand of an object of $\U$,
and its degree-$n$ vanishing follows from \eqref{env:kvamme}.
Conversely, let $P\in\mathcal P$ and $B\in\E$. Choose a
$\U$-resolution $0\to U_t\to\cdots\to U_0\to B\to0$ in $\E$
with $t\le n-1$. Rigidity gives successive injections, and hence
\[
 \Ext^1_{\E}(P,B)\lhook\joinrel\longrightarrow
 \Ext^{t+1}_{\E}(P,U_t).
\]
The latter group vanishes by rigidity if $t+1<n$, and by
\eqref{env:kvamme} and the definition of $\mathcal P$ if $t+1=n$.
Thus $P$ is projective. The dual argument identifies the injectives.
Compare also \cite[Lemma~7.1]{Kvamme}.

For each nonprojective indecomposable $U\in\U$, choose a nonsplit
deflation onto $U$ and precompose it with a deflation from an object
of $\U$. The composite is a nonsplit deflation onto $U$, so every
indecomposable component belongs to the radical of $\U$. Start with a
deflation from $\U$ onto an arbitrary $B\in\E$. Retain the projective
source summands and replace each nonprojective summand by the
deflation just constructed. The radical of $\add T$ is nilpotent,
since $\operatorname{End}_\Lambda(T)$ is finite dimensional. After
finitely many steps the composite deflation has the form
$(p,0):P'\oplus W\to B$, with $P'\in\add\mathcal P$. The map $p$ is surjective in $\mathcal A$, and
$\ker(p,0)\cong\ker p\oplus W$. Since $\ker(p,0)$ and $W$ belong
to $\E$, closure under additive complements gives $\ker p\in\E$.
Thus $p$ is an $\E$-deflation.
The dual construction gives enough injectives. For finite-type exact
categories over a field, compare
\cite[Proposition~3.8 and Corollary~3.15]{enomotoex}. Here only
$\U$, rather than the whole envelope, needs a finite additive
generator.
\end{proof}

\begin{theorem}\label{env:first}
Assume $\U=\add T$ and define
\[
 d=\inf\{q>0\mid \Ext^q_\Lambda(P,I)\ne0
            \text{ for some }P\in\mathcal P,\ I\in\mathcal I\},
 \qquad \inf\varnothing=\infty.
\]
For all $A,B\in\E$ the comparison $c^q_{A,B}$ is an isomorphism
when $0\leq q<d$. If $d$ is finite, then $d\geq n+1$ and
$c^d_{A,B}$ is injective for all $A,B$. For any conflation
$0\to K\to P_0\to A\to0$ with $P_0$ projective in $\E$,
\[
 \operatorname{coker}c^d_{A,B}\ \cong \ker\big[\Ext^d_\Lambda(P_0,B)\longrightarrow\Ext^d_\Lambda(K,B)\big].
\]
For a pair $P,I$ attaining $d$, the comparison in degree $d$ has
zero source and nonzero target. In particular, $d$ is the first degree
of failure on the whole envelope, and $d=\infty$ if and only if
$D^b(\E)\to D^b(\mathcal A)$ is fully faithful.
\end{theorem}

\begin{proof}
Rigidity gives vanishing in degrees $1,\ldots,n-1$, and the
definition of $\mathcal P$ gives vanishing in degree $n$. We first show that $\Ext^j_\Lambda(P,B)=0$ whenever
$P$ is $\E$-projective, $B\in\E$ and $0<j<d$. For $j=1$ use ordinary
extension closure of $\E$ in $\mathcal A$, which identifies the ambient
group with $\Ext^1_{\E}(P,B)=0$. For $j\geq2$ take a conflation
$0\to B\to I_0\to B'\to0$ with $I_0$ injective in $\E$.
In the ambient long exact sequence the two groups
$\Ext^{j-1}_\Lambda(P,B')$ and $\Ext^j_\Lambda(P,I_0)$ vanish by
induction and the definition of $d$, respectively. The desired
vanishing follows.

Fullness gives the comparison in degree zero, and extension closure
gives it in degree one. For $q\ge2$, compare the connecting maps
\[
 \Ext^{q-1}(K,B)\longrightarrow\Ext^q(A,B)
\]
for the conflation $0\to K\to P_0\to A\to0$ in the two categories.
The map in $\E$ is an isomorphism because $P_0$ is projective there.
The ambient map is an isomorphism for $q<d$ by the vanishing just
proved. Naturality and induction give the comparison in every degree
below $d$. For $q=d<\infty$, the ambient connecting map is injective
because $\Ext^{d-1}_\Lambda(P_0,B)=0$. Its image equals that of
$c^d_{A,B}$ by the comparison in degree $d-1$. Exactness at
$\Ext^d_\Lambda(A,B)$ and $\Ext^d_\Lambda(P_0,B)$ now gives the
cokernel formula. The pair defining $d$ witnesses nonsurjectivity,
since $P$ is projective in $\E$.

When $d=\infty$ the comparisons are isomorphisms in all degrees.
For stalk objects, morphisms into nonnegative shifts are Yoneda
extension groups, and morphisms into negative shifts vanish. Every
bounded complex is obtained from shifts of stalk objects by the
triangles of its finite filtration by degree. Applying the long exact
Hom sequences to these triangles in both variables proves full
faithfulness. Conversely,
derived full faithfulness gives all the comparison isomorphisms.
\end{proof}

Coulembier and Mazorchuk give a related criterion for extension
fullness in abelian categories using injective objects
\cite[Proposition~2]{coulembier}. Theorem~\ref{env:first} also
locates the first obstruction for the exact envelope considered here.

\begin{corollary}\label{env:bound}
If $\Lambda$ is representation-finite and $N$ is the number of
isomorphism classes of indecomposable nonprojective $\Lambda$-modules,
then $d=\infty$ or $n+1\leq d\leq N$. Thus fully faithful derived
inclusion is equivalent to the vanishing of
$\Ext^q_\Lambda(P,I)$ for $P\in\mathcal P$, $I\in\mathcal I$ and
$n<q\leq N$. The bound $N$ is attained.
\end{corollary}
\begin{proof}
If $P,I$ attain $d$, dimension shifting gives
$\Ext^1_\Lambda(\Omega^{d-1}P,I)\ne0$, where $\Omega$ is taken
in $\mathcal A$. By additivity one can choose indecomposable
nonprojectives $P=Z_0,Z_1,\ldots,Z_{d-1}$ so that $Z_{i+1}$ is a
summand of $\Omega Z_i$ and $\Ext^1_\Lambda(Z_{d-1},I)\ne0$.
If $Z_i\cong Z_j$ for $i<j$, delete the $j-i$ steps between them.
Along the resulting chain, additivity and dimension shifting give
$\Ext^{d-(j-i)}_\Lambda(P,I)\ne0$, contradicting the minimality of
$d$. Hence $d\leq N$. In the Nakayama case a nonzero
syzygy of an indecomposable is indecomposable, so the calculation
follows a single orbit.

For sharpness take $\Lambda=kA_{rn+1}/J^2$ with its vertices numbered
from $0$ to $rn$, arrows pointing to the right, and $r\geq2$. Write
$S_i$ for the simples and set $\U=\add(S_0\oplus S_{rn})$. The
positive extensions between these two objects vanish except for
$\Ext^{rn}_\Lambda(S_0,S_{rn})\cong k$, since
$\Omega S_i=S_{i+1}$ until the projective $S_{rn}$ is reached.
Thus $\U$ satisfies the hypotheses, all its objects are projective
and injective in its envelope, and $d=rn$. The $rn$ nonprojective
simples are all the nonprojective indecomposables, giving $N=rn$.
\end{proof}

\begin{remark}\label{env:efface}
The following criterion also applies to $\U$ without a finite additive
generator. Under the hypotheses of \cite[Theorem~C]{Kvamme} in an
essentially small exact category $\mathcal A$, the derived inclusion
is fully faithful if and only if every $\xi\in\Ext^q_{\mathcal A}(U,V)$ with
$U,V\in\U$ and $q>n$ can be killed by pullback along an $\E$-deflation
$U'\to U$, $U'\in\U$. In particular,
$\Ext^{>n}_{\mathcal A}(\U,\U)=0$ suffices.

Indeed, the same effacement holds on $\U$ in degrees below $n$ by
rigidity and in degree $n$ by pulling back an admissible
representative along its last deflation. For a general target
$Y\in\E$, induct on the length of a $\U$-resolution in $\E$, using
its final conflation $0\to K\to U_0\to Y\to0$. To kill a class
against $Y$ with source in $\U$, first kill its connecting image
against $K$ by induction. The pulled-back class then lifts to a
class against $U_0$, which can be killed by a second deflation from
$\U$. For general sources first use a deflation from $\U$.
Thus the restricted ambient extension functor is weakly effaceable
in every positive degree. Universality of the Yoneda $\delta$-functor
identifies it with the intrinsic extension functor. Conversely, pull
an intrinsic representative back along its last deflation, then
refine this deflation by one from $\U$.
\end{remark}

\section{The Yoneda comparison for radical-square-zero Nakayama algebras}
\label{fam:section}

Fix $n\ge2$ and $r\ge1$. Let $Q$ be the line with vertices
$0,\ldots,rn$ or the cycle with vertices $\mathbb Z/(rn)$, oriented
by $i\to i+1$. Put $\Lambda=kQ/J^2$. For each arrow $i\to i+1$,
the projective cover $P_i$ of the simple $S_i$ has radical $S_{i+1}$
and is also injective. On the line $S_0$ is injective and $S_{rn}$
is projective.

Write $T_b=S_{bn}$, with $b\in\{0,\ldots,r\}$ on the line and
$b\in\mathbb Z/r$ on the cycle. The $T_b$ and the $P_i$ generate an
$n$-cluster tilting subcategory $\M$. It is the unique such subcategory
on the line, and unique up to rotation on the cycle
\cite[Proposition~2.14(b) and Theorem~B]{Vaso}. The spacing of the
marked simples can also be read from the projective resolutions.
For $q>0$, the group $\Ext^q_\Lambda(S_i,S_j)$ is one-dimensional
if the forward walk of length $q$ from $i$ exists and ends at $j$,
and is zero otherwise. Indeed, $\Omega S_i=S_{i+1}$ at every arrow
and every nonzero syzygy is simple. Rigidity forces successive marks
to be at least $n$ steps apart. If the $n$th vertex after a mark exists,
it has no nonzero extension in degrees $1,\ldots,n-1$ from a marked
simple, so it is itself marked by the perpendicular equality. Conversely,
every simple strictly between two marks has a nonzero lower extension
from the preceding mark and one to the next mark. These observations,
together with the projective-injective modules, give both perpendicular
equalities. All the required approximations exist by finite
representation type. The line has a marked simple at each end, and
on the cycle the projective-injectives alone do not satisfy the
perpendicular equalities.

Let $H$ be a subset of the mark indices and $C$ a subset of the arrow sources. Write
\[
 \U(H,C)=\add\big(\{T_b:b\in H\}\cup\{P_i:i\in C\}\big).
\]
Every additive summand-closed subcategory of $\M$ has this form.

\begin{proposition}\label{fam:closed}
The subcategory $\U(H,C)$ is $n$-extension closed if and only if, whenever $b,b+1\in H$, all the projectives $P_{bn},\ldots,P_{bn+n-1}$ belong to it. On the cycle the condition is read cyclically, including the case $r=1$.
\end{proposition}
\begin{proof}
The only nonzero degree-$n$ extensions between indecomposable marked objects have source $T_b$ and target $T_{b+1}$. A generator is the minimal sequence
\[
 0\longrightarrow T_{b+1}\longrightarrow P_{bn+n-1}\longrightarrow\cdots
 \longrightarrow P_{bn}\longrightarrow T_b\longrightarrow0.
\]
Its internal differentials are radical. Lemma~\ref{minimalrep} therefore
shows that its middle terms occur as summands in every representative
of the same class in $\M$, proving necessity. For arbitrary endpoints, each source is paired with at most one target, and conversely. Changes of basis at the two ends therefore put all the coefficient matrices independently in rank normal form. Each nonzero rank summand is represented by the displayed sequence, and zero summands have split representatives. Transport along the endpoint isomorphisms gives the required representative of the original class.
\end{proof}

Assume the condition of Proposition~\ref{fam:closed} and put
$\U=\U(H,C)$. Unless every mark of a cycle is retained, a \emph{run}
is a maximal segment of consecutive retained marks. For each run
include every vertex from its first mark to its last in the forward
direction, and write $I_H$ for the union of these segments of vertices.
An isolated mark contributes one vertex. Put $I_H=\varnothing$ if
$H=\varnothing$, and take all vertices when every mark of a cycle
is retained. In the latter case we regard the entire cycle as one
filled run.

\begin{theorem}\label{fam:yoneda}
The exact envelope of $\U$ in $\operatorname{mod}\Lambda$ is
\[
 \E_{\U}=\add\big(\{S_i:i\in I_H\}\cup\{P_i:i\in C\}\big)
\]
with the inherited exact structure. For $i,j\in I_H$ and $q>0$,
$c^q_{S_i,S_j}$ is an isomorphism between one-dimensional spaces
if the forward walk of length $q$ from $i$ ends at $j$ and lies
entirely in a filled run. In all other cases its source is zero.
In particular, every comparison map on $\E_{\U}$ is injective.

For $H\ne\varnothing$, put $T_H=\bigoplus_{b\in H}T_b$. Form a graded
quiver on the retained marks with one arrow from each mark to its
next retained mark in the forward direction, whenever there is one.
Give the arrow the degree of that forward walk, measured in arrows of
$Q$. On the cycle a single retained mark gives a loop of degree $rn$.
Then $\Ext^*_\Lambda(T_H,T_H)$ is the graded path algebra of this
quiver, with path composition given by Yoneda splicing. The image of
$\Ext^*_{\E_{\U}}(T_H,T_H)$ is the subalgebra generated by the
components in degrees $0$ and $n$.
\end{theorem}

\begin{proof}
Suppose first that $H$ is nonempty and that some mark is omitted
if $Q$ is a cycle. Let $\mathcal F$ denote the displayed additive
subcategory. A nonzero ambient extension of degree one between its
indecomposables has the form
\[
 0\longrightarrow S_{i+1}\longrightarrow P_i\longrightarrow S_i
   \longrightarrow0
\]
up to isomorphism. Whenever both $i$ and $i+1$ lie in $I_H$, the
arrow $i\to i+1$ lies in a filled run, and
Proposition~\ref{fam:closed} gives $P_i\in\mathcal F$.
For direct sums of simples, degree-one classes decompose into
independent matrix blocks as in the proof of that proposition.
The $P_i$ are projective-injective over $\Lambda$, so adjoining their
summands gives no further extension classes. Thus $\mathcal F$ is
extension closed.

Let $v$ be the last vertex of a run. The simple $S_v$ is projective
in $\mathcal F$, since $\Ext^1_\Lambda(S_v,-)$ vanishes on all its
indecomposables. For $i$ preceding $v$ in the run, the displayed short
exact sequences give a projective resolution of $S_i$ in $\mathcal F$
ending on the left at $S_v$. Its successive syzygies are the simples
on the segment from $i+1$ to $v$. Applying $\Hom(-,S_j)$ gives a copy
of $k$ exactly in the degrees of the walks asserted in the theorem:
the differentials induce zero maps on these Hom spaces. The
corresponding extension is represented by the same resolution segment
as its ambient generator. Hence its comparison is an isomorphism.
Additivity and the projective-injectivity of the $P_i$ give the
comparison for arbitrary objects.

Every simple of $\mathcal F$ outside $\U$ lies strictly between two
successive marks. The computed lower extensions from the preceding
mark and to the next mark detect it in the two perpendiculars.
The covers $P_i\to S_i$ and inclusions $S_i\to P_{i-1}$ at these
vertices are admissible. Adjoining them to finite right and left
approximations gives admissible approximations. On $\U$ use identity
maps. Thus $\U$ is $n$-cluster tilting in $\mathcal F$. Every
length-$n$ walk between retained marks lies in one run, giving the
degree-$n$ comparison on all endpoints in $\U$ by additivity. Since
$\mathcal F$ is also summand closed, uniqueness in
\cite[Theorem~C]{Kvamme} gives $\mathcal F=\E_{\U}$.

If $H=\varnothing$, the retained projective-injectives form a split
exact category and already give the exact envelope. If all marks of
a cycle are retained, closure forces all the $P_i$ to be retained.
Here $\U=\M$ and its envelope is $\operatorname{mod}\Lambda$.

For the algebra assertion, choose as generator for each arrow the
resolution segment between its two marks. Splicing successive
segments gives the segment of the concatenated walk. Each source
and degree determine at most one path, and every nonzero ambient
extension between retained simples gives such a path. A path survives
in the relative algebra precisely when each of its arrows has degree
$n$. This proves the assertion about the image. It also holds after
adjoining the selected $P_i$ to $T_H$, since inclusion is full and
these extra summands contribute no positive-degree extensions.
\end{proof}

\begin{corollary}\label{fam:first-failure}
Among successive retained marks, let $d$ be the smallest forward distance strictly larger than $n$, with $d=\infty$ if there is none. For $H=\varnothing$ take $d=\infty$. If $d$ is finite, it is the first degree in which comparison fails for any pair of objects of $\E_{\U}$, and a pair of marks already witnesses failure. The functor $D^b(\E_{\U})\to D^b(\operatorname{mod}\Lambda)$ is fully faithful exactly when $H$ is empty or a single run on the line, and exactly when $H$ is empty or full on the cycle.

For a nonempty marking on the line or a nonempty proper marking on the cycle, if the longest run has $\ell$ marks then $\operatorname{gldim}\E_{\U}=n(\ell-1)$. On a cycle with $r\ge2$, a single retained mark has $d=rn$, the number of indecomposable nonprojective $\Lambda$-modules.
\end{corollary}
\begin{proof}
Any ambient walk between filled vertices which leaves a run and ends at a filled vertex must cross an entire gap from a run's last mark to the next run's first mark. This also covers a return to the same run around the cycle. The shortest such gap gives a comparison $0\to k$ at its two marks, and no other endpoints can fail earlier. In the absence of a gap every comparison is an isomorphism.
The assertion on derived full faithfulness follows from
Theorem~\ref{env:first}. The relative projective resolution at the first simple of a longest run has length $n(\ell-1)$ and has a nonzero extension of that degree to the last simple when $\ell>1$. All other resolutions are no longer. For a singleton on the cycle the first gap is one full turn, and the $rn$ simple modules exhaust the nonprojective indecomposables.
\end{proof}

\begin{example}\label{fam:cyclic-example}
Take $n=3$, $\Lambda=kC_{12}/J^2$, $H=\{0,1\}$ and retain all $P_i$. The two selected simples are $S_0$ and $S_3$. The envelope adds $S_1,S_2$. Its nonzero degree-three generator $x:S_0\to S_3$ is represented by
\[
 0\longrightarrow S_3\longrightarrow P_2\longrightarrow P_1\longrightarrow P_0
 \longrightarrow S_0\longrightarrow0.
\]
The ambient graded quiver has a return arrow $y:S_3\to S_0$ of degree nine, represented by the segment through $P_3,\ldots,P_{11}$. The relative algebra contains $x$ and both vertex idempotents. The return arrow witnesses the first failure, and the two length-two paths give nonzero degree-twelve self-extensions. This is a connected nonsplit example: adjacent length-two projectives have a nonzero map between them, and both selected simples receive projective covers. More generally, on the cycle with $r\ge3$, retaining the first two marks and all $P_i$ gives the first failure in degree $(r-1)n$. Thus even for connected nonsplit structures there is no finite detection bound depending only on $n$.
\end{example}

\begin{example}[Additively equivalent subcategories with different induced structures]
\label{comp:additive}
For every $n\ge2$, take the line on $0,\ldots,2n$ in
Proposition~\ref{fam:closed}. Inside its $n$-cluster tilting
subcategory consider
\[
 \mathcal A=\add\{P_0,\ldots,P_{n+1}\},\qquad
 \mathcal B=\add\{S_0,P_0,\ldots,P_{n-1},S_n\}.
\]
These subcategories are additively equivalent. In each displayed
list, the endomorphism algebra of every object is $k$. Between distinct objects the only nonzero Hom spaces are the
one-dimensional spaces from a position to its immediate predecessor.
Their two-arrow composites vanish: each middle map between projectives
sends the top onto the socle of its target, and the two end maps in
$\mathcal B$ are the top projection and the socle inclusion. Matching
positions and generators therefore gives a $k$-linear equivalence.

Both subcategories are $n$-extension closed by
Proposition~\ref{fam:closed}. All objects of $\mathcal A$ are
projective over $\Lambda$, so its induced structure is split. In
$\mathcal B$ the group $\Ext^n_\Lambda(S_0,S_n)=k$ has generator
\[
  0\longrightarrow S_n\longrightarrow P_{n-1}\longrightarrow
       \cdots\longrightarrow P_0\longrightarrow S_0\longrightarrow0 .
\]
This is the segment of the minimal projective resolution of $S_0$.
Thus transporting the induced structure of $\mathcal B$ to
$\mathcal A$ gives an $n$-exact structure strictly containing the one
induced by the given inclusion of $\mathcal A$.
\end{example}

\appendix

\section{Relative extension generators and replacement}\label{sec:generators}
\subsection{Freezing and generation}
Let $V=\ind\M$ be the finite set of isomorphism classes of
indecomposables in the Nakayama marking $\M$. For a module $E$, let
$s(E)$ be the set of isomorphism classes of its indecomposable summands.
The elementary sequence $\delta_K$ in \eqref{delta} gives a rule
$p_K\Rightarrow q_K$, where
\[
 p_K=s(X_K)\cup s(Y_K),\qquad
 q_K=s(L_K)\cup\bigcup_{j=0}^{n-2}s(R_j).
\]
The rule records which summands closure forces once both end terms are
present. Multiplicities play no role in this rule.

\begin{definition}[Relative $n$-extension generators]\label{def:gen}
For a set $S\subseteq V$, let $\langle S\rangle_n$ be the smallest
$n$-extension closed additive subcategory of $\M$ containing $S$.
Fix any $F\subseteq V$, the \emph{frozen classes}. A set
$G\subseteq V\setminus F$ is a relative $n$-extension generator if
$\langle F\cup G\rangle_n=\M$. Write $\GF$ for the family of all
inclusion-minimal relative generators. Taking $F=\varnothing$ gives
the ordinary notion of an $n$-extension generator. The frozen set
$F$ is arbitrary.
\end{definition}

\begin{definition}[One round and mutual one-round generation]\label{def:round}
For $S\subseteq V$ write $B=F\cup S$ and define
\[
\Phi_F(S)=B\cup\bigcup_{\substack{K\in\K_n\\p_K\subseteq B}}q_K.
\]
Every rule is tested against the same set $B$. A summand first added
in this round can trigger another rule in the next round.
For distinct $G,H\in\GF$ we say they \emph{mutually generate in one
round} when $H\subseteq\Phi_F(G)$ and $G\subseteq\Phi_F(H)$.
Either inclusion may use several elementary sequences.
\end{definition}
\begin{corollary}[Iterating the closure rules]\label{gen}
For $F,S\subseteq V$, put $B_0=F\cup S$ and
$B_{t+1}=\Phi_F(B_t)$. The sequence stabilizes at
\[
 \operatorname{cl}_F(S)=\ind\langle F\cup S\rangle_n .
\]
A set $G\subseteq V\setminus F$ belongs to $\GF$ if and only if
$\operatorname{cl}_F(G)=V$ and
$\operatorname{cl}_F(G\setminus\{g\})\ne V$ for every $g\in G$.
\end{corollary}
\begin{proof}
The operator $\Phi_F$ is extensive and monotone. By
Theorem~\ref{mainthm}, its fixed sets correspond under additive
closure to the $n$-extension closed subcategories containing $F$.
Finiteness of $V$ gives stabilization at the least fixed set
containing $S$. Monotonicity gives the deletion test.
\end{proof}
\begin{remark}[Projective-injective terms]
An injective summand at the left end of an admissible sequence
splits off as an endpoint identity. The same holds for a projective
summand at the right end. Thus no projective-injective occurs in an
end support $p_K$. Freezing a projective-injective leaves the rounds
of appearance of the other classes unchanged. Once all classes that
are not projective-injective have appeared, one further round adds
every projective-injective occurring in a middle support. A
projective-injective outside all middle supports must be supplied
either in $F$ or in every relative generator.
\end{remark}

\begin{proposition}[Information lost on passing to generators]\label{linloss}
In the linear family of Proposition~\ref{linear}, freeze
$F=\{x_1,y_d\}$. Then $\GF$ consists of the $2^{d-2}$ sets obtained
by choosing one member of each pair $\{x_j,y_j\}$ for $2\le j\le d-1$.
\end{proposition}
\begin{proof}
The rectangle with columns $1,d$ produces $y_1,x_d$. For
$1<j<d$, the rectangle with columns $j,d$ produces $y_j$ from $x_j$
and $y_d$, while the rectangle with columns $1,j$ produces $x_j$
from $x_1$ and $y_j$. Thus a choice from each pair generates all
classes in one round. Conversely, every rectangle producing $x_j$
requires $y_j$ at an end, and every rectangle producing $y_j$
requires $x_j$. If both are absent, both remain absent in every
round. The assertion follows by minimality.
\end{proof}
Among the interior labels, two distinct labels are partners exactly when no minimal generator contains both. Thus the family remembers the pairs. Every permutation of the pairs and every independent swap within a pair preserves the family. In particular, when there are at least three interior columns their linear order, even up to reversal, cannot be recovered from the family alone.

\subsection{Replacement along one exact sequence}
\begin{definition}[Directed replacement]\label{def:replacement}
For $G,H\in\GF$, write $G\leadsto_F H$ if there are some
$K\in\K_n$ and $g\in G\cap(q_K\setminus p_K)$ such that
\[
 H\subseteq\bigl(G\setminus\{g\}\bigr)\cup(p_K\setminus F).
\]
Thus we introduce the unfrozen ends of \emph{one specified sequence},
remove an object produced by that sequence, and select any minimal
relative generator contained in the resulting set. A replacement is
\emph{reversible} if both $G\leadsto_F H$ and $H\leadsto_F G$ hold,
not necessarily with the same witness.
\end{definition}
The chosen sequence recovers $g$ once its end terms have been
inserted. The resulting set therefore contains a minimal generator,
and it may contain several. Mutual one-round generation allows
several sequences in each direction.
\begin{proposition}[Directed replacement and additional freezing]\label{walk}
For any $G,H\in\GF$ there exists a directed chain of at most $|V\setminus(F\cup H)|$ replacements from $G$ to $H$. For $D\subseteq V\setminus F$, additional freezing satisfies
\[
 \mathcal G_{F\cup D}=\min_{\subseteq}\{G\setminus D:G\in\GF\}.
\]
\end{proposition}
\begin{proof}
Let $h(v)$ be the first round in which $v$ appears, starting from
$F\cup H$ at round zero. All heights are finite because $H$ generates.
If the current minimal generator $G'$ differs from $H$, then
$G'\nsubseteq H$ by minimality of $H$. Choose $g\in G'$ of maximal
height. Its height is positive, and a rule first producing $g$ has
$h(v)<h(g)$ for every $v\in p_K$. Replace $g$ by $p_K\setminus F$
and pass to an inclusion-minimal generator in the resulting set.
The removed class $g$ is recovered by this rule, so the step is a
directed replacement. The maximum height cannot increase. All
classes inserted at later steps have height strictly below $h(g)$,
so $g$ can never be chosen again. There are at most
$|V\setminus(F\cup H)|$ possible pivots. Once no positive-height
pivot remains, the current minimal generator is contained in $H$
and therefore equals $H$.

For $S\subseteq V\setminus(F\cup D)$, the set $F\cup D\cup S$
generates exactly when $D\cup S$ contains a member of $\GF$.
Taking inclusion-minimal such $S$ gives the displayed equality.
\end{proof}

\begin{proposition}[A finite test for almost split rules]\label{ar-criterion}
Fix $F\subseteq V$, and let $\operatorname{cl}^{\mathrm{AR}}_F(S)$
denote the least fixed set containing $F\cup S$ under only the rules
provided by $n$-Auslander--Reiten sequences in $\M$. These rules
compute the full relative $n$-extension closure for \emph{every}
starting set $S$ if and only if
\[
 q_K\ \subseteq\ \operatorname{cl}^{\mathrm{AR}}_F(p_K)
 \qquad\text{for all }K\in\K_n.
\]
\end{proposition}
\begin{proof}
Necessity follows by starting with $p_K\setminus F$: the full closure
contains $q_K$. For sufficiency, let $B$ be any set containing $F$
and closed under the almost split rules. If $p_K\subseteq B$, monotonicity
gives $q_K\subseteq\operatorname{cl}^{\mathrm{AR}}_F(p_K)
\subseteq B$. Thus $B$ is closed under all the elementary rules,
and the main classification identifies the two fixed-point closures.
\end{proof}
In $kA_6/J^5$ the starting set $\{x_2,y_4\}$ triggers no width-one
rectangle, while the width-two rectangle adds $y_2,x_4$ immediately.
Thus the almost split rules miss part of the closure for
$F=\varnothing$. In the linear family of Proposition~\ref{linear},
freezing every projective supplies all $y_j$. Starting from the right
end $x_i$ of a rectangle of width $j-i$, successive width-one
rectangles then supply $x_{i+1},\ldots,x_j$. The criterion above
therefore holds for this choice of $F$.

\begin{corollary}[Almost split rules for every frozen set]\label{ar-semibrick}
Under the hypothesis of Proposition~\ref{ar-splice}, the $n$-almost
split rules give $\Phi_F(S)$ in one round for every $F,S\subseteq\ind\M$.
In particular $\operatorname{cl}^{\mathrm{AR}}_F(S)=\operatorname{cl}_F(S)$,
where the right side is the full relative closure. These conclusions hold
whenever the indecomposables outside $\M$ form a semibrick.
\end{corollary}
\begin{proof}
Every elementary sequence is $n$-almost split by
Proposition~\ref{ar-splice}, and each $n$-almost split sequence is
elementary. Thus the same end supports give the same middle supports in
Definition~\ref{def:round}. For a semibrick the endomorphism rings
are division rings and the Hom spaces between distinct members vanish.
This excludes every irreducible map between its members.
\end{proof}
There is also a functorial interpretation. Under the semibrick
hypothesis, the indecomposable objects surviving in
\({}^{\perp_{n-2}}\M/[\M]\) are pairwise Hom-orthogonal bricks.
Thus the corresponding functor category is semisimple by
\cite[Theorem~3.2 and Proposition~3.9]{DemonetLiu}.
Proposition~\ref{ar-splice} identifies the terms of the sequences
directly from the ordinary Auslander--Reiten quiver.

\section{Generation data and inequivalent induced structures}\label{sec:recover}
\subsection{Recovering boundary orders}

\begin{proposition}[Reconstructing the linear boundary]\label{striprec}
Use the notation of Proposition~\ref{linear}.
Delete the two projective-injectives $y_1,x_d$ and denote the remaining set of labels by $V$. The directed relation
\[
R(X,Y)\quad\Longleftrightarrow\quad\Ext^2_\Lambda(X,Y)\ne0,
\qquad X,Y\in V,
\]
determines a labelled two-row strip with one empty position in each row. Conversely the strip determines $R$ and all elementary extension term lists with the omitted positions indicated. Filling the two positions with their original labels recovers the complete lists.
\end{proposition}
\begin{proof}
Proposition~\ref{linear} gives exactly the lists
\[
0\longrightarrow y_j\longrightarrow y_i\longrightarrow x_j
\longrightarrow x_i\longrightarrow0\qquad(i<j).
\]
For $i<d$ one has $\Omega x_i=[i+1,m)$, so \eqref{liftwindow} gives $\Ext^2(x_i,y_j)\cong k$ exactly for $i<j$, and zero otherwise. All $y_i$ are projective and all $x_j$ injective, so these are all the pairs in $R$.

To recover the labels in order, form $E(X)=\{Y:R(X,Y)\}$ from the input. The nonempty supports have distinct sizes and form the strictly decreasing chain
\[
E(x_1)\supsetneq\cdots\supsetneq E(x_{d-1}),\qquad
E(x_i)=\{y_{i+1},\ldots,y_d\}.
\]
Place the corresponding sources in the upper row in decreasing order of support size. With $E_d=\varnothing$ and $E_i=E(x_i)$, put the unique element of $E_{i-1}\setminus E_i$ in lower position $i$ for $2\le i\le d$. Leave the lower first and upper last positions empty. Every operation is determined by $R$ and commutes with relabelling.

Conversely select any two columns $i<j$. The upper left and lower right labels give the right and left end terms, respectively. Read the middle terms from lower left to upper right. This gives exactly the displayed list, with empty positions retained as placeholders. Reading just the ordered ends returns $R$. Starting with the strip, the chain of supports returns its original rows and column matching.
\end{proof}

\begin{proposition}[The cyclic short-arc relation]\label{cyclic}
Let $\Lambda=kC_{2r}/J^3$, $r\geq5$, and write $S_i=[i,i+1)$, $V_i=[i,i+2)$, $P_i=[i,i+3)$. For a parity $\varepsilon$, consider $\M_{V,\varepsilon}=\add(\bigoplus_iP_i\oplus\bigoplus_{i\equiv\varepsilon\pmod2}V_i)$. This is a $3$-cluster tilting subcategory. Its elementary $3$-exact sequences are
\[
0\to V_{i+4}\to P_{i+3}\to V_{i+2}\to P_i\to V_i\to0,
\qquad i\equiv\varepsilon\pmod2.
\]
With projectives frozen the nonprojective generation rule is $V_i,V_{i+4}\Rightarrow V_{i+2}$.
\end{proposition}
\begin{proof}
The degree-one and degree-two groups in \eqref{eq:cubic-ext} give
both perpendiculars in \eqref{ct}. An unmarked $V_j$ has first
extensions to and from marked modules of length two, and each $S_j$
has a nonzero extension in degree one or two in each direction.
Among unmarked indecomposables, those satisfying
$\Ext^1_\Lambda(K,\M_{V,\varepsilon})=0$ are precisely the simples $S_{i+2}$
with $i\equiv\varepsilon\pmod 2$. By Lemma~\ref{approxlem}, the minimal
left approximation of $S_{i+2}$ is its socle inclusion into $P_i$,
with cokernel $V_i$. The successive minimal right approximations
$V_{i+2}\twoheadrightarrow S_{i+2}$ and
$P_{i+3}\twoheadrightarrow S_{i+3}$ have kernels $S_{i+3}$ and
$V_{i+4}$, respectively. Theorem~\ref{mainthm} gives the list.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,scale=.9]
\foreach \shiftx/\lenend/\newstart/\lenmid/\panel in
 {0/2/2/2/{Pure marking},8.8/1/0/2/{Mixed marking}}{
 \begin{scope}[shift={(\shiftx,0)}]
 \draw[gray!75] (0,0) circle(.83) (0,0) circle(1.58);
 \foreach \j in {0,...,11}{
   \pgfmathsetmacro{\ang}{90-30*\j}
   \fill (\ang:.83) circle(1pt) (\ang:1.58) circle(1pt);
   \node at (\ang:1.83) {\scriptsize $\j$};}
 \foreach \a in {0,4}{
   \draw[nblue,thick] plot[domain=0:1,samples=35,variable=\t]
        ({90-30*(\a+\lenend*\t)}:{.83+.75*\t});}
 \draw[nred,very thick,densely dashed]
   plot[domain=0:1,samples=35,variable=\t]
        ({90-30*(\newstart+\lenmid*\t)}:{.83+.75*\t});
 \node at (0,-2.23) {\panel};
 \end{scope}}
\begin{scope}[shift={(4.4,0)}]
 \draw[gray!75] (0,0) circle(1.47);
 \foreach \j in {0,...,5}{\pgfmathsetmacro{\ang}{90-60*\j}
  \coordinate (v\j) at (\ang:1.47);
  \fill (v\j) circle(1.4pt);
  \node at (\ang:1.82) {$T_{\j}$};}
 \draw[nblue,thick] (v0)--(v2);
 \fill[nred] (v1) circle(3pt);
 \node at (0,-2.23) {Frozen disk};
\end{scope}
\end{tikzpicture}
\caption{One implication on the six-point disk of $kC_{12}/J^3$.
On each annulus the solid blue curves are the ends and the dashed red
curve is the new nonprojective middle summand. On the left,
$V_0,V_4$ produce $V_2$; on the right, $S_0,S_4$ produce $V_0$.
Both read $T_0,T_2\Rightarrow T_1$ after all projectives are frozen.
The mixed marking and its projective middle terms are described below.}
\label{fig:cyc}
\end{figure}
\begin{proposition}[Reconstructing the cyclic boundary]\label{diskrec}
In Proposition~\ref{cyclic} freeze all projectives. Let $V$ be the remaining indecomposable classes, with their indices forgotten, and let $\mathcal G$ denote the family of minimal relative generators on $V$. The labelled disk with its neighbour rule determines $(V,\mathcal G)$ and is recovered from it up to rotation and reversal. Its short chords specify the entire projected one-round operation.
\end{proposition}
\begin{proof}
In the original cyclic order, write $T_j=V_{2j+\varepsilon}$. The nonprojective part of each elementary extension is the implication
$T_{j-1},T_{j+1}\Rightarrow T_j$. Two consecutive omitted labels prevent each other from entering at any stage. If no two omissions are consecutive, each omitted label enters in the first round. Hence the generating sets are precisely the complements of sets with no consecutive pair. Taking the inclusion-minimal generating sets gives the forward construction.

For the inverse, declare distinct $u,v$ to be neighbours precisely when
\[
\text{every }G\in\mathcal G\text{ meets }\{u,v\}.
\]
Indeed, $V\setminus\{u,v\}$ contains a minimal generating set exactly when it generates, and the forward criterion says that this happens precisely when $u,v$ are nonconsecutive. The test therefore recovers both neighbours of each label. Choose a first label and one of its neighbours, then continue at each step through the neighbour different from the preceding label. The recovered adjacencies are those of the original cyclic order, so this visits every label once before returning. The two choices account exactly for rotation and reversal.

For each recovered label $u$ draw the short chord between its two neighbours. It prescribes adjoining $u$ when both ends are present. For $r\ge5$ two such chords cross in their interiors exactly when the corresponding omitted labels are consecutive. Thus the recovered short chords give both the original one-round rule on every subset and the original family of minimal generators. The construction commutes with all bijections of labels preserving $\mathcal G$.
\end{proof}
The disk records projective-frozen generation. To read the actual projective terms or the direction of the $3$-extension, use the annular model of Proposition~\ref{cyclic}.
\paragraph{Comparison with the $3\mathbb Z$ condition.}
An $n\mathbb Z$-cluster tilting subcategory is closed under $n$th syzygies \cite{HKV}. In the present right-module convention the cover of $V_i$ has kernel $S_{i+2}$ and the cover of $S_j$ has kernel $V_{j+1}$. Consequently
\[
 \Omega V_i=S_{i+2},\qquad \Omega^2 V_i=V_{i+3},\qquad
 \Omega^3 V_i=S_{i+5}.
\]
For $\Ext^3(V_i,V_j)$ the lift test gives $i+3<j\le i+5<j+2\le i+6$. For fixed $i$ the unique possible lifted target has $j=i+4$, where the group is one-dimensional. The annular labels are read modulo $2r$. The annulus selects this end before the approximations in Proposition~\ref{cyclic} supply $V_{i+2}$. Distinct marked $V$'s are Hom-orthogonal and their endomorphism rings equal $k$. Every map from a projective to $V_i$ lifts to $P_i$, and every map from $V_{i+4}$ to an injective extends over $P_{i+3}$. Hence the two end maps are almost split and the displayed elementary sequence is $3$-almost split.

For $i$ of the chosen parity, $V_i$ belongs to $\M_{V,\varepsilon}$ and $S_{i+5}$ does not. Thus the annular rule computes extensions in a $3$-cluster tilting subcategory outside the $3\mathbb Z$ setting of \cite{HKV}.

\paragraph{A reversible replacement on the six-point disk.}
Freeze all projectives. For $r=6$, identify sets of $T_j$ with their subscripts. The omitted sets $\{0,3\}$ and $\{1,3,5\}$ are maximal sets with no adjacent pair. Their complements are the minimal generators
\[
 G=\{1,2,4,5\},\qquad H=\{0,2,4\}.
\]

These sets also admit a reversible replacement in the sense of
Definition~\ref{def:replacement}. In $H$ expand $0$ into $5,1$,
using $5,1\Rightarrow0$; the resulting set is $G$.
In $G$ expand $1$ into $0,2$, using $0,2\Rightarrow1$.
The set now contains $H$, so the redundant $5$ can be dropped.
The two directions use different $3$-exact sequences.

\begin{corollary}[Mutual one-round generation in the two families]
In the linear family with $F=\{x_1,y_d\}$ and the pure cyclic family with all projectives frozen, every pair of distinct minimal relative generators admits mutual one-round generation in the sense of Definition~\ref{def:round}.
\end{corollary}
\begin{proof}
Proposition~\ref{linloss} and Proposition~\ref{diskrec} show that every generator reaches the full set in one round. The two inclusions in Definition~\ref{def:round} follow.
\end{proof}
To determine which of these pairs admits a directed replacement,
one must record the individual rectangles or short chords that
produce each summand.

\subsubsection*{The mixed subcategories}
For even $r$, fix a residue $a$ modulo four. The mixed subcategories $D_a$ and $E_a$ both contain all projectives. For $i\equiv a\bmod4$, add $S_i,V_i$ in type $D$ and $S_i,V_{i-1}$ in type $E$. To verify the perpendicular conditions it suffices to compute the following target indices. An entry $j$ denotes the unique index modulo $2r$ at which the
indicated group is nonzero. Each nonzero group has dimension one.
\begin{equation}\label{eq:cubic-ext}
\begin{array}{c|cc}
 & S_j & V_j\\ \hline
 \Ext^1(S_i,-)&i+1&i+1\\
 \Ext^1(V_i,-)&i+2&i+1\\
 \Ext^2(S_i,-)&i+3&i+2\\
 \Ext^2(V_i,-)&i+3&i+3
\end{array}
\end{equation}
Indeed, the projective covers give $\Omega S_i=V_{i+1}$ and $\Omega V_i=S_{i+2}$. Applying the overlap inequalities to these kernels modulo maps that extend to the cover gives the first two rows. Dimension shifting gives the other two. Substituting the selected residues into each perpendicular in \eqref{ct} returns the selected objects. To determine the admissible kernels only the first two rows are required. The table lists the elementary sequences, with the terms displayed in
the order $Y_K,R_1,R_0,L_K,X_K$. In each row $i\equiv a\pmod4$.
\[
\begin{array}{c|c|c|ccc|c}
 &K&Y_K&R_1&R_0&L_K&X_K\\ \hline
D&S_{i+1}&S_{i+4}&P_{i+2}&P_{i+1}&V_i&S_i\\
D&S_{i+2}&V_{i+4}&P_{i+3}\oplus S_{i+4}&P_{i+2}&P_i&V_i\\
D&V_{i+1}&V_{i+4}&P_{i+3}&P_{i+1}&P_i&S_i\\ \hline
E&V_{i+1}&S_{i+4}&V_{i+3}&P_{i+1}&P_i&S_i\\
E&V_i&V_{i+3}&P_{i+2}&P_i&P_{i-1}\oplus S_i&V_{i-1}\\
E&S_{i+1}&S_{i+4}&P_{i+2}&P_{i+1}&P_{i-1}&V_{i-1}
\end{array}
\]
The differentials in the table can be read from interval overlaps.
Between two consecutive terms take each nonzero overlap component.
When a differential passes through a direct sum, choose opposite
signs on the two paths in the composite. For example, in the
second row for $D$, the minimal left approximation of $S_{i+2}$
is its inclusion in $P_i$. Its minimal right approximation is the
top quotient $P_{i+2}\twoheadrightarrow S_{i+2}$, with kernel
$V_{i+3}$. Maps from marked modules to $V_{i+3}$ are generated by the
quotient $P_{i+3}\twoheadrightarrow V_{i+3}$ and the socle inclusion
$S_{i+4}\hookrightarrow V_{i+3}$. The kernel of their sum is
$V_{i+4}$. Dually, the second row for $E$ uses the map
$V_i\to P_{i-1}\oplus S_i$ whose components are the radical
inclusion and the top quotient. Its cokernel is $V_{i-1}$.
In every row the sequence is exact, its maps are radical, and the
last kernel is the displayed indecomposable $K$. Theorem~\ref{mainthm} makes the table exhaustive for arbitrary end terms. On the boundary disk place $X_{2j}=S_{a+4j}$. Between this vertex and $X_{2j+2}$ place $X_{2j+1}=V_{a+4j}$ in type $D$ and $X_{2j+1}=V_{a+4j+3}$ in type $E$. Reading the nonprojective middle terms gives precisely $X_{j-1},X_{j+1}\Rightarrow X_j$ for both choices.

\subsection{Two different higher exact structures}
For an $n$-cluster tilting subcategory of a self-injective algebra,
let $\mathbb E(X,Y)=\Ext^n_\Lambda(X,Y)$ and define $\EP$
to be the smallest additive subbifunctor generated by all classes
which admit a representative whose \emph{every} middle term is
projective. Whenever the ambient projective modules are exactly the
$n$-projectives of $\M$, the definition uses only admissible
sequences and the $n$-projectives of $\M$. Hence an $n$-exact
equivalence identifies the resulting subbifunctors.
\begin{proposition}\label{ideal}
Suppose $\Lambda$ is self-injective and $X,Y\in\M$. In $\st\Lambda$
take the intersection of the two full additive subcategories closed
under stable isomorphism
\[
 \W=\underline{\M}\cap\Omega^n\underline{\M}.
\]
Under dimension shifting one has
\[
 \EP(X,Y)=[\W](\Omega^nX,Y)\ \subseteq\
 \shom_\Lambda(\Omega^nX,Y)\cong\Ext^n_\Lambda(X,Y),
\]
where the bracket denotes maps factoring through an object of $\W$.
\end{proposition}
\begin{proof}
The stable syzygy functor is an autoequivalence for a self-injective algebra. Dimension shifting identifies the class of an $n$-step projective resolution ending in $X_0$ with the identity of its left syzygy, up to the stable identification of that syzygy with $\Omega^nX_0$. If its left end is in $\M$, this object lies in $\W$. Pullbacks act by precomposition with $\Omega^n a$ and pushouts by postcomposition with $b$. Sums factor through direct sums in $\W$.

Conversely take a factorization $\Omega^n X\to W\to Y$ with $W\in\W$. Choose $X_0\in\M$ and identify $W$ stably with $\Omega^n X_0$. The minimal syzygy belongs to $\M$, since stable isomorphism of finite-dimensional modules identifies their nonprojective summands and $\M$ contains all projectives. Its projective resolution gives a class in $\EP(X_0,\Omega^nX_0)$. Fullness of the stable autoequivalence writes the first factor as $\Omega^n a$ after this identification. Pull back along $a$ and push out along the second factor. The resulting class is the prescribed map.
\end{proof}

For the cyclic algebra in Proposition~\ref{cyclic}, projectives
are precisely the intrinsic $3$-projectives in the pure and mixed
categories considered below. In particular $\EP$ is an invariant of
their $3$-exact structures.
\begin{proposition}\label{difference}
Take even $r\ge6$, and compare the pure category $\M_{V,0}$ with the mixed category $D_0$ defined above, in each case freezing all $P_i$. After the frozen classes are discarded from the outputs, the two
one-round operators agree under the cyclic correspondence of labels. In the pure category $\EP=0$, while in the mixed category $\EP=\mathbb E\ne0$. In particular their $3$-exact categories are inequivalent.
\end{proposition}
\begin{proof}
One has $\Omega^3V_i=S_{i+5}$ and $\Omega^3S_i=V_{i+4}$. Thus $\W=0$ in the pure case. In the mixed case $\W$ is additively generated by the $V_{i+4}$ with $i\equiv0\pmod4$. For each such $i$ the identity of $V_{i+4}$ gives
\[
 \gamma_i:\quad 0\to V_{i+4}\to P_{i+3}\to P_{i+1}\to P_i\to S_i\to0.
\]
Write $\pi_i:V_i\twoheadrightarrow S_i$ for the top projection. On syzygies, $\Omega^3\pi_i$ is the socle inclusion $S_{i+5}\hookrightarrow V_{i+4}$ up to a nonzero scalar. Lifting the projection to the respective projective covers induces first the inclusion $S_{i+2}\hookrightarrow V_{i+1}$, then the projection $V_{i+3}\to S_{i+3}$, and then the stated inclusion. The two single endpoint actions and their composite are
\[
\begin{array}{c|l|l}
\text{class}& \text{stable map}& \text{unfrozen generation rule}\\ \midrule
\gamma_i &1_{V_{i+4}}&\text{no new arc}\\
(\pi_{i+4})_*\gamma_i &V_{i+4}\twoheadrightarrow S_{i+4}
                  &S_i,S_{i+4}\Rightarrow V_i\\
\pi_i^*\gamma_i & S_{i+5}\hookrightarrow V_{i+4}
                  &V_i,V_{i+4}\Rightarrow S_{i+4}\\
(\pi_{i+4})_*\pi_i^*\gamma_i &0&\text{no new arc}
\end{array}
\]
The two middle rows are nonzero. Indeed, the top quotient $V_{i+4}\to S_{i+4}$ cannot extend to
$P_{i+3}$, whose top is $S_{i+3}$. The socle inclusion
$S_{i+5}\to V_{i+4}$ cannot extend either, since
$\Hom_\Lambda(P_{i+3},V_{i+4})=0$. Their middle terms, ordered left to right, are respectively $(P_{i+2},P_{i+1},V_i)$ and $(P_{i+3}\oplus S_{i+4},P_{i+2},P_i)$ by the mixed elementary sequences. The double action kills the socle in the top quotient.

Up to scalar, the nonzero stable maps from $V_{i+4}$ to marked indecomposables are its identity and its top quotient. The socle inclusion into $V_{i+4}$ similarly spans the only nonzero space of stable maps from $S_{i+5}$ to a marked indecomposable. This follows from interval overlap, and exhausts all mixed $\Ext^3$ groups by additivity. Thus the $\gamma_i$ generate the entire restricted bifunctor. In each category all nonprojective marked objects occur on the right of a nonsplit extension, so the $3$-projective objects are precisely the projectives of $\Lambda$. The distinction in $\EP$ is therefore invariant under $3$-exact equivalence.
\end{proof}

\subsection{Enough projectives and injectives after restriction}
\label{comp:fourmarks}

\begin{proposition}\label{comp:enough}
In the two markings of Proposition~\ref{difference}, retain all $P_i$
and the first four consecutive labels of the common disk. Write
$\U_{\mathrm p}$ and $\U_{\mathrm m}$ for the resulting additive
subcategories in the pure and mixed cases. Both are $3$-extension
closed. The pure subcategory has neither enough $3$-projectives nor
enough $3$-injectives; the mixed subcategory has both.
\end{proposition}

\begin{proof}
By \cite[Definition~5.3]{Jasso}, the subcategory has enough
$3$-projectives if every object is the right endpoint of an
admissible sequence with all three middle terms $3$-projective.
The condition for $3$-injectives is dual. In the pure
case put $T_j=V_{2j}$ for $0\le j\le3$. By
Proposition~\ref{cyclic} the only elementary sequences with retained
ends run from $T_{j+2}$ on the left to $T_j$ on the right, $j=0,1$.
Their only nonprojective middle summand is $T_{j+1}$, so closure
follows from Theorem~\ref{mainthm}. Among the four $T_j$, precisely
$T_2,T_3$ are relatively projective and $T_0,T_1$ relatively
injective. In particular, every admissible sequence ending at $T_0$
either has an endpoint identity on $T_0$ or contains
\[
       0\to T_2\to P_3\to T_1\to P_0\to T_0\to0
\]
as a direct summand, by Theorem~\ref{mainthm}. Both alternatives
force a nonprojective middle summand. Dually, a sequence starting at
$T_3$ has an endpoint identity on $T_3$ or contains the elementary
sequence with middle summand $T_2$, which is not relatively injective.

In the mixed case set $(A,B,C,D)=(S_0,V_0,S_4,V_4)$. By the
type $D_0$ calculation in Proposition~\ref{difference}, the elementary
sequences with retained ends are exactly
\[
\begin{aligned}
 0&\to C\to P_2\to P_1\to B\to A\to0,\\
 0&\to D\to P_3\to P_1\to P_0\to A\to0,\\
 0&\to D\to P_3\oplus C\to P_2\to P_0\to B\to0 .
\end{aligned}
\]
This list gives closure, and shows that $C,D$ are the relatively
projective marks and $A,B$ the relatively injective marks. Every $P_i$
is projective-injective. The last two rows provide projective middle
terms for $A,B$; the first two rows provide injective middle terms
for $C,D$. The other objects use split sequences, and finite direct
sums complete the verification.
\end{proof}

\begin{example}[Failure of comparison in degree four]\label{comp:fourth}
On $kC_{12}/J^3$ take $\U=\add(V_0\oplus V_6)$ in the pure even
marking. Proposition~\ref{cyclic} gives $\Ext^3_\Lambda(\U,\U)=0$,
so $\U$ is $3$-extension closed. The two generators are Hom-orthogonal bricks with endomorphism ring
$k$. After changes of bases, each map in $\U$ is a direct sum of
identity and zero maps. Thus $\U$ is closed under kernels and
cokernels. Rigidity gives closure under ordinary extensions. Its canonical exact envelope is $\U$ with the
split exact structure (equivalently, apply \eqref{env:kvamme}).
Since $\Omega^2V_i=V_{i+3}$, self-injectivity gives
\[
 \Ext^4_\Lambda(V_0,V_6)
   \cong\underline{\Hom}_\Lambda(V_6,V_6)=k,\qquad
 \Ext^4_{\E_{\U}}(V_0,V_6)=0 .
\]
The stable identity survives because $V_6$ is nonprojective. Thus
comparison can already fail in degree $n+1$ in this cubic family.
\end{example}

\section*{Acknowledgment}
OpenAI's ChatGPT was used in preparing this revision to edit the
exposition, check references, and assist with proof details and
computations in finite examples.

\end{document}